\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{xcolor,microtype,fancyhdr,titlesec,needspace}
\usepackage{caption}
\usepackage{hyperref}
\definecolor{ink}{HTML}{142C43}
\definecolor{teal}{HTML}{056960}
\definecolor{slate}{HTML}{496373}
\newcommand{\PaperTitleFirst}{Faster Computation of Equivalent}
\newcommand{\PaperTitleLast}{Positive Definite Integral Quadratic Forms}
\newcommand{\PaperAuthor}{Jianwei Li}
\newcommand{\PaperEmail}{lijianweithu@gmail.com}
\newcommand{\PaperTitle}{\PaperTitleFirst\space\PaperTitleLast}
\hypersetup{pdftitle={\PaperTitle},
 pdfauthor={\PaperAuthor},pdfsubject={Integral quadratic forms and exact linear algebra},
 pdfkeywords={positive semidefinite forms, integer relations, unimodular transformation},
 colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,bookmarksnumbered=true}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection}{.62em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .6ex minus .25ex}{1.05ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .5ex minus .25ex}{.8ex}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\size}[1]{\lVert #1\rVert_{\max}}
\newcommand{\colnorm}[1]{\lVert #1\rVert_1}
\newcommand{\cost}{\widetilde O}

\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\lift}{L_{\ast}}
\newcommand{\Tc}{T_{\mathrm c}}
\newcommand{\Trw}{T_{\mathrm r}}
\newcommand{\Ec}{E_{\mathrm c}}
\newcommand{\Er}{E_{\mathrm r}}
\DeclareMathOperator{\den}{den}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ctr}{ctr}
\DeclareMathOperator{\rnd}{round}
\DeclareMathOperator{\row}{row}
\DeclareMathOperator{\rk}{rank}
\newcommand{\radZ}{\operatorname{rad}_{\ZZ}}
\newcounter{alg}
\newenvironment{methodbox}[1]{\par\medskip\noindent\begin{minipage}{\linewidth}
\small\color{ink}\hrule height .75pt\smallskip
\textbf{#1}\par\smallskip\hrule height .3pt\smallskip\color{black}}
{\par\smallskip{\color{ink}\hrule height .6pt}\end{minipage}\par\medskip}
\newenvironment{procedure}[2]{\refstepcounter{alg}\label{#1}%
\begin{methodbox}{Algorithm \thealg.\enspace #2}}{\end{methodbox}}
\setlist[enumerate]{label=\arabic*.,leftmargin=1.95em,itemsep=2pt,topsep=3pt,parsep=0pt}
\title{\PaperTitle}
\author{\PaperAuthor}
\date{}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{20}{24}\selectfont\bfseries\color{ink}\PaperTitleFirst\\[2pt]\PaperTitleLast\par}
\vspace{7pt}
{\large \PaperAuthor\par}
{\small \href{mailto:\PaperEmail}{\texttt{\PaperEmail}}\par}
\end{center}
\vspace{-2pt}
\begin{abstract}
Let $P$ be a nonzero positive semidefinite integral matrix of order $n$ and
rank $d$. We compute a positive definite integral matrix $Q$ and an explicit
unimodular matrix $U$ such that
\[
 UPU\tr=\diag(0_{n-d},Q),\qquad
 \size Q\le d\size P,\qquad
 \size U\le\frac{\size P^{d/2}}{\sqrt{\det Q}} .
\]
Here $\size P$ denotes the largest absolute entry of $P$. With
$\ell=\lceil\log_2(2+n\size P)\rceil$, we give two deterministic algorithms
that compute both matrices in $\cost(n^2d\ell)$ bit operations, hence
$\cost(n^3\ell)$ in the worst case. Neither requires Hermite normal form.

\textbf{The improved cubic bound is worst-case optimal up to polylogarithmic
factors for the explicit outputs of both algorithms.}
On one family of inputs, $U$ alone occupies $\Omega(n^3\ell)$ bits.
On another, every algorithm that lifts a prescribed quotient basis
must write this many bits, even when the basis entries lie in
$\{0,\tfrac12,1\}$.

The first algorithm chooses the basis and its lifts in one elimination
pass. The second computes integer relations independently of the basis.
Both recover $U$ by inverting integer matrices with small entries.
When $n-d=1$, both minimize $\size U$ over all unimodular splittings.
\end{abstract}

\noindent{\small\textbf{Mathematics Subject Classification (2020).} Primary 11Y16. Secondary 11E12, 15B36.\par}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

The form $(15x_1+3x_2+5x_3)^2$ represents exactly the squares,
since $3\cdot2-5=1$. Replacing it by $y^2$ makes the represented
integers easy to recognize. How can we recover all their original
representations? For $49$, the solutions $y=\pm7$ lift to
$\pm(0,14,-7)\tr$. Adding all integer relations among $15,3,5$ to
these two vectors gives every solution in the original variables.

In general, a positive semidefinite form induces a positive definite
form on the quotient by its radical. Recovering the original variables
requires a basis of the radical and one lift for each quotient basis vector.
A single unimodular matrix records both. Its entries can be so large that
writing this matrix determines the worst-case running time of our algorithms.

Let $P\in\ZZ^{n\times n}$ be symmetric and positive semidefinite.
Write $d=\rk P$ and $r=n-d$. We identify $P$ with the form
$x\mapsto x\tr Px$ on $\ZZ^n$ and write
$\radZ(P)=\{x\in\ZZ^n:Px=0\}$ for its integral radical.
We seek a positive definite matrix $Q\in\ZZ^{d\times d}$ and a
matrix $U\in\GL_n(\ZZ)$ satisfying
\begin{equation}\label{eq:split}
 UPU\tr=\begin{pmatrix}0_r&0\\0&Q\end{pmatrix}.
\end{equation}
Here $0_r$ is the zero matrix of order $r$. We call $P$ and $Q$
\emph{equivalent} in the sense of \eqref{eq:split}. Throughout the
paper, the radical comes first. We partition $U$ by rows as
\begin{equation}\label{eq:column}
 U=\begin{pmatrix}U_0\\U_1\end{pmatrix},\qquad
 U_0\in\ZZ^{r\times n},\qquad U_1\in\ZZ^{d\times n}.
\end{equation}
The columns of $U_0\tr$ form a basis of $\radZ(P)$. Those of
$U_1\tr$ lift a basis of $\ZZ^n/\radZ(P)$ with Gram matrix $Q$.

\subsection{Main results}
For a matrix $M$, let $\size M=\max_{i,j}|M_{ij}|$. A colon selects all
indices, so $M_{:,j}$ is column $j$ and $M_{i,:}$ is row $i$. Write $P_{I,I}$
for the principal submatrix on $I$. All logarithms are binary. We set
$\ell=\lceil\log(2+n\size P)\rceil$ and use $\cost$ to suppress factors
polylogarithmic in $n$ and $\ell$.

\begin{theorem}[Deterministic splitting]\label{thm:main}
Let $P\in\ZZ^{n\times n}$ be nonzero, symmetric and positive
semidefinite of rank $d$. Each of Algorithms~\ref{alg:one}
and~\ref{alg:split} computes a positive definite integral matrix
$Q$ and a unimodular matrix $U$ satisfying \eqref{eq:split} and
\begin{align}
 \size{Q}&\le d\size{P},\label{eq:qbound}\\
 \size{U}&\le
 \sqrt{\frac{\max_{|I|=d}\det P_{I,I}}{\det Q}}
 \le \frac{\size{P}^{d/2}}{\sqrt{\det Q}}.\label{eq:ubound}
\end{align}
Each algorithm uses $\cost(n^2d\ell)$ deterministic bit operations,
including rank determination and writing both matrices, without
computing a Hermite normal form (HNF). Algorithm~\ref{alg:split}
can also lift a prescribed basis as in Section~\ref{sec:alt}
within this bound. If $n-d=1$, both minimize $\size U$ over all
pairs $(Q,U)$ satisfying \eqref{eq:split}.
\end{theorem}

Neither algorithm evaluates the maximum in \eqref{eq:ubound}.
Given $P$ alone, both use its \emph{column rank profile}, the list of
indices at which the column rank increases in input order.

\paragraph{Worst-case optimality.}
We count the bits of the signed binary entries of $U$ separately.
By \eqref{eq:ubound}, their total length is $O(n^2(1+d\log\size P))$.
An upper bound on the largest entry alone cannot show that writing the
matrix takes cubic time. For that, many entries must be large simultaneously.

\begin{theorem}[Output lower bounds]\label{thm:output}
The cubic bound $\cost(n^3\ell)$ in Theorem~\ref{thm:main} is worst-case
optimal up to polylogarithmic factors in the following two senses.
\begin{enumerate}[label=(\roman*),ref=\roman*]
\item\label{item:plain}
On an infinite family of inputs $P$ with $n=2d$, the explicit transformation
returned by each of Algorithms~\ref{alg:one} and~\ref{alg:split} requires
$\Omega(n^3\ell)$ bits.
\item\label{item:fixed}
On an infinite family with $n=d+1$, a prescribed quotient basis satisfying
\eqref{eq:saved} forces \emph{every} integral lift of its columns to occupy
$\Omega(n^3\ell)$ bits in total. The basis entries belong to $\{0,\tfrac12,1\}$.
\end{enumerate}
\end{theorem}

Part~\textup{(\ref{item:plain})} concerns the choices made by our algorithms
given $P$ alone. Part~\textup{(\ref{item:fixed})} applies to every algorithm
that preserves the specified quotient coordinates. Section~\ref{sec:optimal}
proves both statements and shows how a change of radical basis shortens the
output in part~\textup{(\ref{item:plain})}. Whether unrestricted splitting
admits a subcubic algorithm remains open.

\paragraph{The size of the largest coefficient in nullity one.}
Suppose $r=1$ and let $k$ be a primitive generator of $\radZ(P)$.
Every admissible $U$ has first row $\pm k\tr$. Thus
$\size U\ge\max_i|k_i|$. To see that the first bound in
\eqref{eq:ubound} attains this minimum, let $A$ consist of the
last $d$ rows of $U^{-\mathsf T}$ and put
$I_i=\{1,\ldots,n\}\setminus\{i\}$. Then $P=A\tr QA$.
Deleting row $1$ and column $i$ of $U^{-\mathsf T}$ gives
$A_{:,I_i}$. By the cofactor formula and $|\det U|=1$,
$|\det A_{:,I_i}|=|(U\tr)_{i1}|=|k_i|$. Hence
\[
 \det P_{I_i,I_i}=(\det A_{:,I_i})^2\det Q=k_i^2\det Q.
\]
Thus the first upper bound in \eqref{eq:ubound} is exactly
$\max_i|k_i|$, the lower bound forced by the radical.

For $P=0$ we return the empty form and $U=I_n$. For $d=n$ we return
$Q=P$ and $U=I_n$. Unless stated otherwise, assume $0<d<n$ below.
In particular, $\size P=\max_iP_{ii}\ge1$.

\Needspace{9\baselineskip}
\subsection{Recovering all representations}

By unimodularity, every $x\in\ZZ^n$ can be written uniquely as
\[
 x=U_0\tr z+U_1\tr y,\qquad z\in\ZZ^r,\quad y\in\ZZ^d.
\]
Equation~\eqref{eq:split} gives $x\tr Px=y\tr Qy$ and
$U_1Px=Qy$. In particular, $x\mapsto Q^{-1}U_1Px$ is an integral
map. For each $y\in\ZZ^d$ its fiber is the coset
\begin{equation}\label{eq:fiber}
 \{x\in\ZZ^n: Q^{-1}U_1Px=y\}=U_1\tr y+U_0\tr\ZZ^r .
\end{equation}
For any integer $t$, the solutions of $y\tr Qy=t$ thus index
disjoint cosets whose union is the full set of solutions of
$x\tr Px=t$.

This description also accommodates a constraint $c\tr x=b$ with
$c\in\ZZ^n$ and $b\in\ZZ$. Within the coset indexed by $y$, it
reduces to
\[
 (U_0c)\tr z=b-(U_1c)\tr y.
\]
If $U_0c\ne0$, solvability is equivalent to divisibility of the
right-hand side by the gcd of the entries of $U_0c$. If $U_0c=0$,
the right-hand side must vanish.

\Needspace{9\baselineskip}
\subsection{Previous algorithms and coefficient growth}\label{sec:prior}

Li and Nguyen~\cite[Algorithm~8 and Theorem~4.3]{LN} use extended
gcd operations and size reduction to compute $Q$ and $U$ directly
from $P$. Their algorithm satisfies \eqref{eq:qbound} and uses
\[
 O\!\left(n^2(r+1)d^{\theta-1}
 \mathsf B\bigl(d(\log d+\log\size{P})\bigr)\right)
\]
bit operations, where $\theta$ is a square matrix multiplication
exponent and $\mathsf B$ is quasi-linear with fast integer arithmetic.
When $d,r=\Theta(n)$, Theorem~\ref{thm:main} reduces this bound from
$\cost(n^{3+\theta}\ell)$ to $\cost(n^3\ell)$ and improves the coefficient
bound for $U$.

Table~\ref{tab:prior} distinguishes two input models. If $P=AA\tr$ and
$UA=\binom{0}{B}$, then
$Q=BB\tr$ gives \eqref{eq:split}. An integral factor $A$ with
$d$ columns need not exist. For example, $\diag(2,0)$ has rank
one but cannot equal $AA\tr$ for any $A\in\ZZ^{2\times1}$.

\begin{table}[!ht]
\centering
\caption{Output guarantees and bit costs for $d,r=\Theta(n)$ with fast integer arithmetic.}
\label{tab:prior}
\begingroup
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.21}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Method & Uses HNF & Output & Bound on $\size{U}$ & Bit operations\\
\midrule
\multicolumn{5}{@{}l}{\textit{Quadratic form $P\in\ZZ^{n\times n}$ of rank $d$. All three methods give $\size{Q}\le d\size{P}$.}}\\[2pt]
Li--Nguyen~\cite{LN} & No & $Q,U$ & $(2d^2\size{P}^{5/2})^{dr}$ & $\cost(n^{3+\theta}\ell)$\\
\textbf{Algorithm~\ref{alg:one}} (one pass) & No & $Q,U$ & $\size{P}^{d/2}/\sqrt{\det Q}$ & $\cost(n^3\ell)$\\
\textbf{Algorithm~\ref{alg:split}} (two passes) & No & $Q,U$ & $\size{P}^{d/2}/\sqrt{\det Q}$ & $\cost(n^3\ell)$\\
\midrule
\multicolumn{5}{@{}l}{\textit{Integer generators $A\in\ZZ^{n\times d}$ of rank $d$. The rows of $B$ form a basis of the row lattice of $A$.}}\\[2pt]
Li--Nguyen~\cite{LN16} & No & $B$ & --- & $\cost(n^{2+\theta}\ell_A)$\\
Li--Nguyen~\cite{LN} & Yes & $B,U$ & $C_A$ & $\cost(n^{1+\theta}\ell_A)$\\
Klein--Reuter~\cite{KR} & No & $B$ & --- & $\mathsf{LS}+\cost(n^3\ell_A)$\\
\bottomrule
\end{tabular*}
\par\smallskip
\begin{minipage}{\linewidth}
\footnotesize
The pass counts assume that only $P$ is given. Both new algorithms satisfy the
sharper bound~\eqref{eq:ubound}.
For the second group, $\ell_A=\lceil\log(2+n\size{A})\rceil$ and
$C_A=\max\{d^{d+1}\size{A}^{2d},\,2^d d^{d/2+1}\size{A}^{d+1}\}$ by~\cite[Thm.~3.10]{LN}.
The first generator bound covers the basis computation in~\cite[Appendix~H.1]{LN16}.
In~\cite[Thm.~5]{KR}, applied to $A\tr$, $\mathsf{LS}$ is the cost of an exact
solve with $d$ equations and $r$ right-hand sides.
A dash indicates that the quoted complexity covers the basis alone.
\end{minipage}
\endgroup
\end{table}

Klein and Reuter~\cite[Theorems~3, 5 and~11]{KR} combine a joint
linear solve with elimination at coordinates of maximum fractionality.
The product of the pivot orders controls the elimination cost.
Bounding $\size U$ also requires control of the coefficients of the
lifts and the integer relations.

Three recent results on exact linear algebra are particularly relevant.
Li's ordered rank-profile algorithm~\cite[Theorem~3]{LiQR} selects the
principal submatrix directly from $P$. Zhou and Wang~\cite[Theorem~1.2]{ZW}
also compute the column rank profile and give fast algorithms for Smith
and Hermite forms. Their Smith generators do not include the two unimodular
multipliers. We use a two-sided version of the digit expansion in
\cite[Section~2.2]{ZW} to recover our bounded lifts by exact inversion
\cite[Theorem~1]{LiInv}. Section~\ref{sec:cost} gives the reduction.

\paragraph{A fixed order of gcd updates.}
For $g'=\alpha g+\beta t=\gcd(g,t)>0$, a standard update is
\[
 [\,g\ t\,]
 \begin{pmatrix}\alpha&-t/g'\\ \beta&g/g'\end{pmatrix}
 =[\,g'\ 0\,].
\]
Applying the same updates to the identity records the coefficients
of the gcd and the corresponding integer relations.

Take even $m\ge4$, let $a=(4m,2m-2,2m-1)$ and set $P=a\tr a$.
The first two entries have gcd $2$. Every coefficient vector
$v=(v_1,v_2,0)\tr$ for this gcd satisfies
\[
 2mv_1+(m-1)v_2=1 .
\]
Since $(m-1)^2\equiv1\pmod{2m}$, we have
$v_2\equiv m-1\pmod{2m}$ and hence $|v_2|\ge m-1$.
The next update produces the relation $2e_3-(2m-1)v$, whose second
entry has absolute value at least $(2m-1)(m-1)$.
Here $Q=[1]$ and \eqref{eq:ubound} gives $\size U\le4m$.
Thus this update order can force quadratic growth where linear
growth suffices. Section~\ref{sec:large} gives
an explicit transformation for the same family.

\Needspace{7\baselineskip}
\subsection{Two ways to lift a quotient basis}\label{sec:overview}

Choose an ordered list of $d$ indices for which the corresponding
principal submatrix $G$ is nonsingular. We call such a list a
\emph{principal support}. Move the support to the first $d$
positions, let $C$ be the upper right block of $P$ in this order,
and solve $GX=C$. As $\rk P=\rk G$, we have
\[
 \Phi=[\,I_d\ X\,],\qquad P=\Phi\tr G\Phi,\qquad
 \Gamma=\Phi\ZZ^n=\ZZ^d+X\ZZ^r .
\]
The map $x\mapsto\Phi x$ identifies $\ZZ^n/\radZ(P)$ with $\Gamma$.
Choosing a column basis $Y$ of $\Gamma$ determines $Q=Y\tr GY$.
To recover $U$, we must lift each column of $Y$ to an integer
vector. For the $j$th column, writing a lift as $\binom{u}{v}$ gives
\[
 u+Xv=Y_{:,j}
 \quad\Longleftrightarrow\quad
 Xv\equiv Y_{:,j}\pmod1,\quad u=Y_{:,j}-Xv .
\]
Vector and matrix congruences hold entrywise. The lattice of
homogeneous solutions
$\Lambda=\{v\in\ZZ^r:Xv\in\ZZ^d\}$ is the same for all $j$.
It therefore suffices to compute a column basis $K$ of $\Lambda$
and a matrix $V$ whose columns solve the respective congruences.
Section~\ref{sec:coordinates} shows exactly how the sizes of
$Y,K,V$ control the size of $U$.

A \emph{pass} means one sequence of coordinate eliminations.
We count the linear solves separately.

\paragraph{Choosing the lifts with the basis (Algorithm~\ref{alg:one}).}
A single pass over the column generators of $\Gamma$ determines
$Y$, $K$ and $V$. At a Klein--Reuter pivot of order $q$, the
pivot row has the form $a/q$. We find a vector $t$ with
$at\equiv1\pmod q$ and a basis $R$ of the lattice
$\{v\in\ZZ^r:av\equiv0\pmod q\}$. The vector $t$ specifies a
lift of the new quotient vector. The columns of $R$ describe the
choices still available at later pivots.

Two properties of $R$ are crucial. Its maximum absolute column sum
is at most $q$, which bounds coefficient growth. Also,
$\rk(R-I_r)\le3$, so we can record each update using at most three
directions. These records suffice to recover $U$ after elimination.
If only $Q$ is needed, discarding them leaves $Y$ and $Q$ unchanged.

\paragraph{Lifting a prescribed basis (Algorithm~\ref{alg:split}).}
Starting from $P$ alone, the first pass constructs $Y$ from the
columns of $X$. The second pass uses the rows of $X$ to recover
the integer relations needed for the lift. Both passes use
B\'ezout identities related to the Cramer sequences of Li and
Nguyen~\cite[Section~4.3]{LN16}. The row pass depends only on $X$.

This separation is useful when representations have already been
computed in a particular basis. Given the ordered support and an
exact basis $Y$ of $\Gamma$ with $\size Y\le1$ and
$\size{Y\tr GY}\le d\size P$, Algorithm~\ref{alg:split} omits
the first pass and preserves the coordinates of every representation.
Saving $Q$ alone would lose this information. For example, $Y$ and
$-Y$ have the same Gram matrix and assign opposite coordinates to
each quotient vector.

\paragraph{Why both algorithms attain the cubic bound.}
A single pivot order can have $\Theta(d\ell)$ bits. The key observation
is that the sum of the bit lengths of all pivot orders in one pass is
only $O(d\ell)$. We use this sum twice. First, it bounds the total
work of the elimination. Second, it bounds the number of auxiliary
variables needed to split large coefficients into short digits.

We keep the equations that generate the lift coefficients and solve
them together. This avoids forming a dense product with a matrix of long
integers. The expanded systems have order $O(n)$ and $O(\ell)$-bit
entries, even when individual lift coefficients are much larger.
Grouping rows and columns and varying the digit length give the stronger
rank-sensitive bound in Theorem~\ref{thm:main}. If only $Q$ is needed,
the column pass of Algorithm~\ref{alg:split} suffices and the cost drops
to $\cost((n^2+nd^2)\ell)$ by Corollary~\ref{cor:onlyq}.

\Needspace{10\baselineskip}

\section{The quotient lattice and the positive definite form}\label{sec:coordinates}
The lifting problem involves two lattices with a common index $\Delta$.
Lemma~\ref{lem:lift} uses this index to bound the entries of $U$ in terms of
the quotient basis $Y$, the homogeneous solutions $K$ and the particular
solutions $V$. Proposition~\ref{lem:small} gives both algorithms a common
rule for choosing $Y$ and recovering its Gram matrix exactly.
\Needspace{5\baselineskip}
\subsection{Coordinates and notation}
\paragraph{Input order.}
Let $\Pi$ be the permutation matrix that puts the ordered support first.
We work with $P=\Pi\tr P_{\mathrm{in}}\Pi$, where $P_{\mathrm{in}}$ is the
input. To restore the original order, permute the columns of $U$. This gives
\begin{equation}\label{eq:return}
 U_{\mathrm{out}}=U\Pi\tr,\qquad
 U_{\mathrm{out}}P_{\mathrm{in}}U_{\mathrm{out}}\tr=UPU\tr=\diag(0_r,Q).
\end{equation}
The permutation $\Pi$ includes any later reordering of the
complementary coordinates. The row partition \eqref{eq:column} stays fixed.

\paragraph{The two lattices.}
Any $d$ linearly independent vectors in a real Gram representation of
$P$ determine a principal support. Section~\ref{sec:support} finds one
directly from $P$. Let $[\,G\ C\,]$ be the first $d$ rows in support order.
Then $G$ is positive definite and $\rk G=\rk P$, so the Schur complement
of $G$ vanishes. Consequently
\begin{equation}\label{eq:gram}
 P=\begin{pmatrix}G&C\\ C\tr&C\tr G^{-1}C\end{pmatrix}
   =\Phi\tr G\Phi,\qquad \Phi=[\,I_d\ X\,],\qquad GX=C .
\end{equation}
The solution $X$ of this system with $r$ right-hand sides determines both lattices
\[
 \Gamma=\ZZ^d+X\ZZ^r,\qquad
 \Lambda=\{v\in\ZZ^r:Xv\in\ZZ^d\}.
\]
The map $v\mapsto Xv+\ZZ^d$ from $\ZZ^r$ onto $\Gamma/\ZZ^d$ has kernel
$\Lambda$. Hence $\ZZ^r/\Lambda\simeq\Gamma/\ZZ^d$. Clearing denominators
in $X$ shows that these groups are finite. We write
\[
 \Delta=[\Gamma:\ZZ^d]=[\ZZ^r:\Lambda]
\]
for their common order. Table~\ref{tab:notation} lists the matrices
used in both constructions.

\begin{prop}[Integrality and index]\label{lem:finite}
For any column basis $Y$ of $\Gamma$, both $S=GY$ and $Q=Y\tr GY$ are integral.
Moreover $Q$ is positive definite and
\begin{equation}\label{eq:index}
 |\det Y|=1/\Delta,\qquad \det Q=\det G/\Delta^2,\qquad
 \Delta\le\size P^{d/2}.
\end{equation}
\end{prop}
\begin{proof}
Since the columns of $Y$ lie in $\Gamma$, we can write $Y=A_0+XV_0$
with $A_0,V_0$ integral. Thus $S=GA_0+CV_0$ is integral. By
\eqref{eq:gram}, $Q$ is the Gram matrix of the columns of
$\binom{A_0}{V_0}$ with respect to $P$, so $Q$ is integral as well.
It is positive definite because $G$ is positive definite and $Y$
is nonsingular. Comparing the covolumes of $\Gamma$ and $\ZZ^d$
gives $|\det Y|=1/\Delta$. Taking determinants in
$Q=Y\tr GY$ yields $\Delta^2\det Q=\det G$. Since $\det Q\ge1$,
Hadamard's inequality gives
$\Delta^2\le\det G\le\prod_iG_{ii}\le\size P^d$.
\end{proof}
\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Matrices common to both constructions, with $r=n-d$.}\label{tab:notation}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcl@{}}
\toprule
Matrix & Dimensions & Defining property or role\\
\midrule
$G,\ C$ & $d\times d,\ d\times r$ & First block row of $P$ in support order\\
$X$ & $d\times r$ & Rational solution of $GX=C$\\
$\Phi$ & $d\times n$ & Quotient map $[\,I_d\ X\,]$ with image $\Gamma$ on $\ZZ^n$\\
$Y$ & $d\times d$ & Column basis of $\Gamma$\\
$K$ & $r\times r$ & Column basis of $\Lambda$ (homogeneous solutions)\\
$V$ & $r\times d$ & Integral solution of $XV\equiv Y\pmod1$\\
$S,\ Q$ & $d\times d$ & Integral matrices $S=GY$ and $Q=Y\tr S$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}
\Needspace{12\baselineskip}
\paragraph{The lifting criterion.}
For a matrix $M$, let $\colnorm M=\max_j\sum_i|M_{ij}|$ be its maximum
absolute column sum. On column vectors this is the usual $\ell_1$-norm.
Since $\size{AB}\le\size A\colnorm B$, we can control the largest
entry of $U$ by bounding the column sums of $K$ and $V$.
\begin{lemma}[Lifting a quotient basis]\label{lem:lift}
Let $Y$ and $K$ be column bases of $\Gamma$ and $\Lambda$,
respectively. If $V\in\ZZ^{r\times d}$ satisfies
$XV\equiv Y\pmod1$, then the matrix $U$ defined by
\begin{equation}\label{eq:direct}
 U\tr=\begin{pmatrix}-XK&Y-XV\\ K&V\end{pmatrix}
\end{equation}
is integral and unimodular, and satisfies \eqref{eq:split} with
$Q=Y\tr GY$. If, in addition,
\begin{equation}\label{eq:sufficient}
 \size Y\le1,\qquad \colnorm K\le\Delta,\qquad
 \colnorm V\le\Delta-1,
\end{equation}
then $\size U\le\Delta\max(1,\size X)$ and \eqref{eq:ubound} holds.
\end{lemma}
\begin{proof}
By definition of $\Lambda$, $XK$ is integral. The congruence for
$V$ makes $Y-XV$ integral as well. Adding $X$ times the lower
block row of $U\tr$ to the upper one gives
\[
 \begin{pmatrix}I_d&X\\0&I_r\end{pmatrix}U\tr
 =\begin{pmatrix}0&Y\\ K&V\end{pmatrix}.
\]
The columns of $K$ span a sublattice of index $\Delta$ in $\ZZ^r$.
Taking absolute determinants therefore gives
$|\det U|=|\det K|\,|\det Y|=\Delta\cdot\Delta^{-1}=1$.
The top block row gives $\Phi U\tr=[\,0\ Y\,]$, which proves
\eqref{eq:split} by \eqref{eq:gram}. Under \eqref{eq:sufficient}, we have
\[
 \size{XK}\le\Delta\size X,\qquad
 \size{Y-XV}\le1+(\Delta-1)\size X .
\]
Together with the bounds on $K$ and $V$, this yields
$\size U\le\Delta\max(1,\size X)$.

To bound $\size X$, let $I(i,j)$ denote the support with its $i$th
index replaced by the $j$th complementary index, for $1\le i\le d$ and
$1\le j\le r$. Up to column order, $\Phi_{:,I(i,j)}$ is the identity
with column $i$ replaced by column $j$ of $X$. By \eqref{eq:gram},
\[
 \det P_{I(i,j),I(i,j)}=\det G\,X_{ij}^2 .
\]
Including the original support gives
$\det G\max(1,\size X)^2\le\max_{|I|=d}\det P_{I,I}$.
Substitute $\Delta^2=\det G/\det Q$ from \eqref{eq:index} and apply
Hadamard's inequality to obtain \eqref{eq:ubound}.
\end{proof}

The proof of Proposition~\ref{lem:finite} gives one choice $V_0$ for
$V$, and $\Lambda$ has a basis because it has finite index in $\ZZ^r$.
The challenge is to meet all three bounds in \eqref{eq:sufficient}
simultaneously. We first construct $Y$. Sections~\ref{sec:one}
and~\ref{sec:alt} give two ways to obtain $K$ and $V$.

\Needspace{5\baselineskip}
\subsection{Coordinate projections and their kernels}\label{sec:first}
For a rational scalar or matrix $A$, let $\den(A)$ be the least
positive integer $m$ for which $mA$ is integral. Write $\ctr_m(x)$
for the representative of $x$ modulo $m$ in $(-m/2,m/2]$ and
abbreviate $\ctr_1$ to $\ctr$. Thus $\ctr(-1/2)=1/2$. We apply
centering and nearest-integer rounding $\rnd$ entrywise. We round
only when the error is strictly less than $1/2$.

Let $v_1,\ldots,v_m$ generate a finite subgroup $\mathcal H$ of
$(\QQ/\ZZ)^k$. In the column pass, $k=d$ and the initial generators
are the columns of $X$ reduced modulo one. We take denominators of
any rational representatives, since integer shifts leave the denominators
unchanged. The image of $\mathcal H$ under projection onto coordinate
$u$ has order
\begin{equation}\label{eq:frac}
 q(u)=\lcm_{1\le j\le m}\den((v_j)_u).
\end{equation}
Klein and Reuter~\cite{KR} call $q(u)$ the \emph{fractionality} of
coordinate $u$. Both algorithms choose a coordinate maximizing
$q(u)$. We break ties by the smallest index in the order at the
start of the pass. If the maximum is one, the group is trivial.

Suppose $q=q(u)>1$. Using centered representatives, set $a_j=q(v_j)_u$
and $a=(a_1,\ldots,a_m)$. The minimality of the common denominator
$q$ implies $\gcd(q,a_1,\ldots,a_m)=1$. The kernel of the projection is
\begin{equation}\label{eq:commonkernel}
 \mathcal H'=\{v\in\mathcal H:v_u=0\}
 =\left\{\sum_j z_jv_j : z\in\ZZ^m,\ az\equiv0\pmod q\right\}.
\end{equation}
The image is the cyclic group generated by $1/q$ modulo one.
Thus a pivot vector with $u$th coordinate $1/q$ exists, and
$|\mathcal H'|=|\mathcal H|/q$.

\begin{prop}[Successive projections]\label{lem:elim}
At each step choose a vector of the current group with pivot coordinate
$1/q$, then continue with generators of the entire kernel
\eqref{eq:commonkernel}. Let $q_1,\ldots,q_s$ be the successive orders
until the group becomes trivial. Then $\prod_i q_i=|\mathcal H|$ for
the initial group $\mathcal H$. The centered pivot vectors, followed by
the standard basis vectors at the unused coordinates, form a basis of
the inverse image of $\mathcal H$ under reduction modulo $\ZZ^k$.
\end{prop}
\begin{proof}
The order drops by a factor $q_i$ at step $i$, proving the product
formula. Each centered pivot vector vanishes at all earlier pivot
coordinates. In pivot order, the resulting basis candidates therefore
form a lower triangular matrix of determinant $\prod_i q_i^{-1}
=1/|\mathcal H|$. Their columns lie in the inverse image of
$\mathcal H$, which contains $\ZZ^k$ with index $|\mathcal H|$.
Equality of covolumes proves that the columns form a basis.
\end{proof}

Algorithm~\ref{alg:one} keeps a basis of the lattice of coefficient
vectors $z$ in \eqref{eq:commonkernel}. The first pass of
Algorithm~\ref{alg:split} keeps only generators of $\mathcal H'$.
A separate row pass supplies the data for the lift.

\Needspace{5\baselineskip}
\subsection{Choosing short representatives in the Gram metric}\label{sec:round}
Arrange the coordinates in pivot order and permute the rows and
columns of $G$ accordingly. The basis of $\Gamma$ from
Proposition~\ref{lem:elim} is then lower triangular with diagonal
entries $1/q_i$ at the pivots and unit columns at the unused
coordinates. Adding integers below the diagonal keeps the columns in
$\Gamma$ and preserves the determinant. We may therefore shift each
column independently while retaining a basis.

The diagonal entries of $Q$ are squared column lengths for the norm
$\|z\|_G=(z\tr Gz)^{1/2}$. We leave unit columns unchanged. For each
other column, keep its pivot $1/q\le1/2$ and first shift every entry
below the pivot into $[0,1)$. To decide which entries to decrease by
one, use the dyadic approximation
\begin{equation}\label{eq:precision}
 p_0=\lceil\log(32d^2\size{P})\rceil,\qquad u_0=2^{-p_0},\qquad
 \wh{x}=u_0\lfloor x/u_0\rfloor .
\end{equation}
For a pivot in row $i$, start with $w=\wh{(1/q)}e_i$ and visit rows
$j=i+1,\ldots,d$ in order. For the entry $x$ in row $j$, put $f=\wh x$.
Replace $w$ by whichever of $w+fe_j$ and $w+(f-1)e_j$ has smaller
squared $G$-norm, choosing the first on a tie. Decrease $x$ by one
precisely when the second vector is chosen. The exact and dyadic
entries receive the same shift because $\wh{x-1}=\wh x-1$.
Finally restore the rows to support order, keeping the columns in
pivot order. Denote the exact and dyadic matrices by $Y$ and $\wh Y$.

\begin{prop}[Size bounds and exact recovery]\label{lem:small}
The resulting matrices satisfy $\size Y\le1$, $\size Q\le d\size P$
and $\size S\le\sqrt d\,\size P$. Rounding $G\wh Y$ and $\wh Y\tr G\wh Y$
entrywise to the nearest integer recovers $S$ and $Q$, respectively.
\end{prop}
\begin{proof}
Since $0\le f<1$, the smaller squared norm is at most the weighted mean
\[
 (1-f)\|w+fe_j\|_G^2+f\|w+(f-1)e_j\|_G^2
 =\|w\|_G^2+f(1-f)G_{jj}\le\|w\|_G^2+\size{P}/4 .
\]
Thus each step increases the squared norm by at most $\size P/4$.
The initial dyadic pivot contributes at most $\size P/4$ as well, so
each nonunit dyadic column has $G$-norm at most $\sqrt{d\size P}/2$.
Each entry differs from its exact counterpart by at most $u_0$.
The triangle inequality and $\|e_j\|_G\le\sqrt{\size P}$ bound the
$G$-norm of the error in a column by $du_0\sqrt{\size P}$. Since
$du_0\le\sqrt d/2$, every exact column, including each unit column,
has $G$-norm at most $\sqrt{d\size P}$.

Cauchy--Schwarz applied to $Q_{ij}=Y_{:,i}\tr GY_{:,j}$ and
$S_{ij}=e_i\tr GY_{:,j}$ gives the bounds on $Q$ and $S$.
The shift rule gives $\size Y,\size{\wh Y}\le1$. Expanding the
difference of the two Gram matrices one factor at a time gives
\[
 \size{G\wh Y-S}\le d\size{P}\,u_0,\qquad
 \size{\wh Y\tr G\wh Y-Q}\le2d^2\size{P}\,u_0<1/2 .
\]
Both errors are strictly below $1/2$. Proposition~\ref{lem:finite}
gives integrality, so rounding recovers both matrices exactly.
\end{proof}

\Needspace{7\baselineskip}
\section{A bounded basis for one congruence}\label{sec:local}
Only Algorithm~\ref{alg:one} needs the construction in this section.
At a pivot of order $q$, the pivot row is $a/q$ with
$\gcd(q,a_1,\ldots,a_r)=1$. The map $v\mapsto av\bmod q$ from
$\ZZ^r$ to $\ZZ/q\ZZ$ is therefore surjective. We need both a
preimage $t$ of $1$ and a basis $R$ of the kernel.

We choose directions whose images generate the cyclic group, then
center the coefficients in those directions. The resulting bounds
on the column sums control the entries of the final transformation.
A factorization of $R-I_r$ through at most three directions keeps
the pivot record small.

\begin{lemma}[Cyclic pivot]\label{lem:pivot}
Let $q>1$ and $1\le r\le n$. Let $a\in\ZZ^{1\times r}$ be primitive
modulo $q$, meaning that $\gcd(q,a_1,\ldots,a_r)=1$. Given its entries
modulo $q$, we can deterministically compute
\[
 R=I_r+AB,\qquad t=Ac,\qquad
 A\in\ZZ^{r\times k},\quad B\in\ZZ^{k\times r},\quad c\in\ZZ^k,\quad k\le3
\]
such that
\begin{gather}
 R\ZZ^r=\{v\in\ZZ^r:av\equiv0\pmod q\},\qquad at\equiv1\pmod q,\qquad \det R=q,\label{eq:cyclic}\\
 \colnorm{R}\le q,\qquad\colnorm{t}\le5q/8,\qquad
 \max(\size A,\size B,\size c)\le q.\label{eq:local}
\end{gather}
The construction takes $\cost(n^2\log(2q))$ bit operations, avoids
HNF and requires no prime factorization of $q$.
\end{lemma}

Choose the smallest index $u$ minimizing $\gcd(q,a_u)$, and set
$g=\gcd(q,a_u)$ and $p=q/g$. Then $p\ge2$ is the largest additive
order of any entry of $a$ modulo $q$. If $g=1$, the image of $e_u$
generates the entire group. Otherwise it generates the subgroup of
multiples of $g$. We then choose a second direction $b$ whose image
generates $\ZZ/g\ZZ$. Requiring $b_{k_0}=1$ at some $k_0\ne u$ lets
us replace $e_{k_0}$ by $b$ in the standard basis while preserving
unimodularity.

\begin{lemma}[Auxiliary vector]\label{lem:aux}
Under the hypotheses of Lemma~\ref{lem:pivot}, suppose $g>1$. One can find an
index $k_0\ne u$ and a vector $b\in\ZZ^r$ satisfying
\begin{equation}\label{eq:aux}
 b_u=0,\qquad b_{k_0}=1,\qquad \gcd(ab,g)=1,\qquad \colnorm{b}\le3p/4
\end{equation}
deterministically in $\cost(n^2\log(2q))$ bit operations without factoring $q$.
\end{lemma}

\begin{proof}
\emph{Assigning prime powers.}
For $m>1$, put
\[
 \mathcal J(m,x)=\gcd\bigl(m,x^{\lceil\log m\rceil}\bmod m\bigr),\qquad \mathcal J(1,x)=1.
\]
If $\pi^e\parallel m$ for a prime $\pi$, then $e\le\lceil\log m\rceil$.
Thus $\mathcal J(m,x)$ retains the full power $\pi^e$ when $\pi\mid x$
and is coprime to $\pi$ otherwise. This separates whole prime powers
without identifying the underlying primes.

Start with $m=g$. For $j=1,\ldots,r$, compute $m'=\mathcal J(m,a_j)$
and $m_j=m/m'$, then set $m\gets m'$. This assigns each full prime
power $\pi^e\parallel g$ to the first index $j$ with $\pi\nmid a_j$.
Primitivity guarantees such an index for every prime dividing $g$. Hence
\begin{equation}\label{eq:blocks}
 \prod_jm_j=g,\qquad \gcd(m_i,m_j)=1\ (i\ne j),\qquad
 m_u=1,\qquad m_j\mid q/\gcd(q,a_j).
\end{equation}
In particular, $m_j\le p$ and $\gcd(a_j,m_j)=1$. Every prime
dividing $m_j$ divides all $a_i$ with $i<j$.

\paragraph{Choosing the coefficients in reverse.}
Set $b_j=0$ whenever $m_j=1$. Let $k_0$ be the largest index with
$m_{k_0}>1$ and set $b_{k_0}=1$. This ensures that $a_{k_0}b_{k_0}$
is coprime to $m_{k_0}$. Process the remaining blocks $m_j>1$ in
decreasing order of $j$. At block $j$, put
\[
 z_0=\sum_{i>j}a_i b_i\bmod g,\qquad h_j=z_0 a_j^{-1}\bmod m_j .
\]
Choose $b_j$ so that $\gcd(h_j+b_j,m_j)=1$. Then the updated sum
$z_0+a_j b_j$ is coprime to $m_j$. Every prime dividing $m_j$ divides
each $a_i$ with $i<j$, so all subsequent choices preserve this property.
At the end $ab$ is coprime to $g$. Maintaining the running sum takes
one modular update per block.

\paragraph{Finding a short shift.}
List the $s_j$ primes at most $16n$ dividing $m_j$. Choose a shift $v$
of least absolute value for which $h_j+v$ is nonzero modulo every
listed prime, choosing the positive shift on a tie. If $s_j=0$, take
$v=0$. For $s_j>0$, Kanold's bound on Jacobsthal's function~\cite{Kanold}
guarantees an integer coprime to the product of these primes in every
interval of $2^{s_j}$ consecutive integers. Applying it to the shifts
from $1-2^{s_j-1}$ through $2^{s_j-1}$ gives $|v|\le2^{s_j-1}$.

If $\gcd(h_j+v,m_j)=1$, set $b_j=v$. Otherwise compute
\[
 D_j=\mathcal J(m_j,h_j+v),\qquad b_j=v+m_j/D_j .
\]
For each prime of $m_j$ at which $h_j+v$ is already nonzero, the
correction $m_j/D_j$ vanishes modulo that prime. For every remaining
prime it is nonzero, since $D_j$ contains the full prime power.
Thus the corrected shift meets the coprimality condition. Every
prime of $D_j$ exceeds $16n$, so the correction is at most $p/(16n)$.

\paragraph{Bounding the total length.}
Let $N$ be the number of blocks $m_j>1$, and let $k_j$ count the
distinct prime divisors of $m_j$. Each such block has $2^{k_j}-1$
squarefree divisors greater than one, all in $\{2,\ldots,p\}$.
These sets of divisors are pairwise disjoint by \eqref{eq:blocks}.
Since $s_j\le k_j$, the sum of the absolute values before correction,
including $b_{k_0}=1$, is at most
\begin{equation}\label{eq:count}
 \sum_{m_j>1}2^{k_j-1}
 =\frac12\left(N+\sum_{m_j>1}(2^{k_j}-1)\right)
 \le\frac{p-1+N}{2}.
\end{equation}
If $p\le16n$, then $m_j\le16n$ for every $j$ and no correction occurs.
Choosing one prime from each nonunit block gives $N$ distinct primes
at most $p$. At most one is even, so $N\le(p+1)/2$. Thus
\eqref{eq:count} gives $\colnorm b\le(3p-1)/4$.
If $p>16n$, then $N\le r\le n<p/16$, and all corrections together
contribute at most $p/16$. In this case
$\colnorm b<p/2+p/32+p/16=19p/32$. Both cases give \eqref{eq:aux}.

\paragraph{Bit cost.}
Write $b_q=\lceil\log(2q)\rceil$. Binary powering in $\mathcal J$ uses $O(\log b_q)$
modular multiplications. With fast integer arithmetic~\cite{BZ}, all assignments,
inversions, sum updates and corrections cost $\cost(nb_q)$. Sieve the primes up to
$16n$ once. Testing them against all blocks and precomputing the forbidden
residues costs $\cost(n^2 b_q)$.

Kanold's bound controls the length of $b$ in \eqref{eq:count}.
To bound the search time we use Iwaniec's estimate~\cite{Iwaniec}.
For $s_j\ge2$, the longest run of inadmissible shifts has length
$O(s_j^2\log^2(2s_j))$. For $s_j=1$, a shift of size at most one
suffices. Begin with the interval $[-1,1]$ and double its radius
until it contains an admissible shift. On an interval of length $L$,
marking forbidden classes and scanning in increasing order of
absolute value takes
\[
 O\left(s_j+L+L\sum_{\pi\ \mathrm{listed}}\frac1\pi\right)
 =O(s_j+L\log(2n))
\]
operations on $O(\log(2n))$-bit indices. Doubling avoids the need to
know the constant in the gap estimate. The search costs
$\cost(1+s_j^2)$ bit operations per block. The prime lists are
disjoint, so $\sum_j s_j^2\le(\sum_j s_j)^2\le(16n)^2$.
The algorithm never needs to compute the counts $k_j$ used in the
length estimate.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:pivot}]
For a multiple $x$ of $g$, define
\[
 f(x)=\ctr_p\bigl((x/g)(a_u/g)^{-1}\bigr).
\]
Since $a_u/g$ is a unit modulo $p$, we have
$a_uf(x)\equiv x\pmod q$ and $|f(x)|\le p/2$. This step works
even when $g$ and $p$ have a common factor.

\emph{Case $g=1$.}
Set $t=f(1)e_u$, $R_{:,u}=pe_u$ and
$R_{:,j}=e_j+f(-a_j)e_u$ for $j\ne u$. Then $aR\equiv0\pmod q$,
$\det R=p=q$ and $\colnorm R\le\max(p,1+p/2)=p$. Also
$\colnorm t\le q/2$. Take $A=e_u$, $c=f(1)$ and let $B$ be
row $u$ of $R-I_r$.

\emph{Case $g>1$.} Take $b,k_0$ from Lemma~\ref{lem:aux} and $z=ab\bmod q$. For
each integer $x$ define
\[
 \beta(x)=\ctr_g(xz^{-1}),\qquad \alpha(x)=f(x-z\beta(x)),\qquad
 w(x)=\alpha(x)e_u+\beta(x)b .
\]
The inverse of $z$ exists modulo $g$, so the argument of $f$ is a multiple of $g$.
We obtain $aw(x)\equiv x\pmod q$. Set $t=w(1)$ and
\begin{equation}\label{eq:R}
 R_{:,u}=pe_u,\qquad R_{:,k_0}=gb+f(-gz)e_u,\qquad
 R_{:,j}=e_j+w(-a_j)\quad(j\notin\{u,k_0\}).
\end{equation}
Every column lies in the kernel. Replacing $e_{k_0}$ by $b$ in the
standard basis gives a change of basis of determinant one. In this
basis, ordering indices $u,k_0$ first in both rows and columns makes
the coefficient matrix of \eqref{eq:R} upper triangular with diagonal
$p,g,1,\ldots,1$. Thus $\det R=pg=q$. In both cases the kernel has
index $q$ by surjectivity, so $R\ZZ^r$ equals the kernel.

For $g\ge2$, the auxiliary bound gives
\[
 \colnorm{R_{:,k_0}}\le3q/4+p/2\le q,\qquad
 \colnorm{w(x)}\le p/2+3q/8\le5q/8<q.
\]
Since $\colnorm{w(x)}$ is an integer strictly below $q$, adding
$e_j$ gives a column of norm at most $q$. Finally set
\[
 A=[\,e_u\ b\ e_{k_0}\,],\qquad c=(\alpha(1),\beta(1),0)\tr,\qquad
 B_{:,j}=\begin{cases}
 (p-1,0,0)\tr&j=u,\\
 (f(-gz),g,-1)\tr&j=k_0,\\
 (\alpha(-a_j),\beta(-a_j),0)\tr&\text{otherwise}.
 \end{cases}
\]
The third direction cancels the column $e_{k_0}$ of $I_r$. These
formulas give the required factorization and entry bounds. After
Lemma~\ref{lem:aux}, forming the factors takes $O(r)$ operations
on $O(\log(2q))$-bit integers.
\end{proof}

\paragraph{An example with a common factor.}
For $q=72$ and $a=(6,9,8)$ the individual orders are $12,8,9$.
Here $p=12$, $g=6$ and $b=(0,1,1)\tr$. Although $\gcd(p,g)=6$,
the construction needs only the inverses of $1$ modulo $12$ and
$17$ modulo $6$. It gives $t=(3,-1,-1)\tr$ and $at=1$.

\Needspace{7\baselineskip}
\section{Single-pass Klein--Reuter elimination}\label{sec:one}
A single pass over the columns of $X$ suffices to choose a quotient
basis and fix its lifts. At each Klein--Reuter pivot~\cite{KR} we keep
the factors from Lemma~\ref{lem:pivot}. They describe the change of
basis in at most three directions. After the last pivot we combine
the records in one exact linear system.
\Needspace{5\baselineskip}
\subsection{One elimination for both outputs}
Start with the $r$ columns of $X$ as generators. Each of the $d$
rows is a possible pivot coordinate. Set $F_0=\ctr(X)$ and
$K_0=I_r$. After pivots in rows $j_1,\ldots,j_i$ we maintain
\begin{equation}\label{eq:inv}
 F_i=\ctr(XK_i),\qquad
 K_i\ZZ^r=\{v\in\ZZ^r:(Xv)_{j_\nu}\in\ZZ\text{ for }1\le \nu\le i\}.
\end{equation}
The algorithm stores $F_i$ and the quotient vectors. Only the
last $K_i$ is needed explicitly, and only when $U$ is requested.

If $F_{i-1}=0$, stop. Otherwise, select row $j_i$ by the
maximum-fractionality rule of Section~\ref{sec:first} and write it
as $a/q_i$. Apply Lemma~\ref{lem:pivot} to obtain
$R_i=I_r+A_iB_i$ and $t_i=A_ic_i$. The update is
\begin{equation}\label{eq:invupdate}
 y_i=\ctr(F_{i-1}t_i),\qquad F_i=\ctr(F_{i-1}R_i),\qquad K_i=K_{i-1}R_i .
\end{equation}

\begin{prop}[The column elimination invariant]\label{prop:pass}
At termination after $s$ pivots, $K_s\ZZ^r=\Lambda$ and $\prod_{i=1}^s
q_i=\Delta$. Appending unit columns for the unused coordinates in increasing order
to $y_1,\ldots,y_s$ gives a basis of $\Gamma$.
\end{prop}
\begin{proof}
The invariant holds at $i=0$. Suppose it holds after $i-1$ pivots.
Every vector satisfying the earlier conditions is $K_{i-1}v$
for some $v\in\ZZ^r$. The new condition on $v$ is precisely
$av\equiv0\pmod{q_i}$. Lemma~\ref{lem:pivot} identifies its
solution lattice with $R_i\ZZ^r$. Since $R_i$ is integral,
centering before multiplication preserves residues, proving
\eqref{eq:inv}. At termination $F_s=0$, so $K_s\ZZ^r=\Lambda$ and
$\prod_iq_i=\det K_s=[\ZZ^r:\Lambda]=\Delta$.

The vector $y_i$ has pivot entry $1/q_i$ because
$at_i\equiv1\pmod{q_i}$. Every element of the current projection
kernel is represented by $F_{i-1}v$ with $av\equiv0\pmod{q_i}$.
Writing $v=R_i z$ shows that the columns of $F_i$ generate this
whole kernel. Proposition~\ref{lem:elim} now gives the basis assertion.
\end{proof}

Apply the shifts of Section~\ref{sec:round} to this basis, keeping its columns in
pivot order and restoring their rows to the support order. Let $Y$ denote the
shifted basis. Define
\begin{equation}\label{eq:KVsingle}
 K=K_s,\qquad V_{:,i}=\begin{cases}
 K_{i-1}t_i & 1\le i\le s,\\
 0 & s<i\le d .
 \end{cases}
\end{equation}
The shifts are integral, so $XV\equiv Y\pmod1$. The induced column norm is
submultiplicative. Hence
\[
 \colnorm{K}\le\prod_iq_i=\Delta,\qquad
 \colnorm{V_{:,i}}\le(q_i-1)\prod_{j<i}q_j\le\Delta-1\quad (i\le s).
\]
Indeed, $\colnorm{t_i}\le5q_i/8$ is an integer strictly below $q_i$,
and the last bound follows by subtracting $\prod_{j<i}q_j\ge1$
from $\prod_{j\le i}q_j\le\Delta$.
Lemma~\ref{lem:lift} gives \eqref{eq:split} and \eqref{eq:ubound}.
The remaining task is to recover $K$ and $V$ without forming the
successive products in \eqref{eq:KVsingle}.

\Needspace{5\baselineskip}
\subsection{One exact system for the transformation}\label{sec:expand}
The factors in \eqref{eq:KVsingle} act successively, and their products
can have large entries. We first record the dependence of each pivot on
the earlier ones. Put $Z_i=K_{i-1}A_i$ and let $k_i$ be the number of
columns of $A_i$. Since $K_i-K_{i-1}=Z_iB_i$, telescoping gives
\[
 K_{i-1}=I_r+\sum_{j<i}Z_jB_j,\qquad
 Z_i=A_i+\sum_{j<i}Z_jB_jA_i .
\]
Thus $Z_i$ depends only on $Z_1,\ldots,Z_{i-1}$. Collect the blocks into
\[
 A=[\,A_1\ \cdots\ A_s\,],\qquad
 B=\begin{pmatrix}B_1\\ \vdots\\ B_s\end{pmatrix},\qquad
 Z=[\,Z_1\ \cdots\ Z_s\,].
\]
Set $k=\sum_i k_i\le3s\le3d$.
Let $\Tc$ be the unit upper triangular matrix of order $k$ with
diagonal blocks $I_{k_i}$ and blocks $(\Tc)_{ji}=-B_jA_i$ for
$j<i$. Define $\Ec\in\ZZ^{k\times d}$ by placing $c_i$ in column
$i$ of block row $i$ and zeros elsewhere. The subscript $\mathrm c$
indicates that the system comes from the column pass.
The preceding recurrence and \eqref{eq:KVsingle} now read
\[
 Z\Tc=A,\qquad K=I_r+ZB,\qquad V=Z\Ec .
\]

To evaluate both products with $Z$ at once, write
$F_{\mathrm c}=[\,B\ \Ec\,]$ and $P_0=[\,I_r\ 0\,]$. Then
\[
 [\,K\ V\,]=P_0+A\Tc^{-1}F_{\mathrm c}.
\]
We solve for $R_{\mathrm c}=\Tc^{-1}F_{\mathrm c}$ directly.
The system also includes the upper block $H$ of $U\tr$,
so there is no separate product of $C$ with a large lift matrix.
Specifically, solve over $\QQ$
\begin{equation}\label{eq:jointone}
 \begin{pmatrix}
   \Tc & 0 & 0\\
   -A & I_r & 0\\
   0 & C & G
 \end{pmatrix}
 \begin{pmatrix}R_{\mathrm c}\\ Z_{\mathrm c}\\ H\end{pmatrix}
 =
 \begin{pmatrix}
   F_{\mathrm c}\\ P_0\\ {[\,0\ S\,]}
 \end{pmatrix}.
\end{equation}
The diagonal blocks are nonsingular. Since $\Tc$ is unit triangular,
$R_{\mathrm c}$ is integral. The second equation gives
$Z_{\mathrm c}=[\,K\ V\,]$. Using $GX=C$ and $GY=S$ in the third
equation gives $H=[\,-XK\ \ Y-XV\,]$. Thus
$U\tr=\binom{H}{Z_{\mathrm c}}$ in support order.
For $s=0$ omit the first block, so $K=I_r$ and $V=0$.
Section~\ref{sec:costone} evaluates \eqref{eq:jointone} in blocks
to keep the cost proportional to the rank.

\Needspace{21\baselineskip}
\begin{procedure}{alg:one}{Single-pass Klein--Reuter elimination}
\textit{Input.} A symmetric matrix $P\in\ZZ^{n\times n}$ with $P\succeq0$, and a flag indicating whether to compute $U$.\\
\textit{Output.} The positive definite part $Q$ and, if requested, an explicit $U$ satisfying Theorem~\ref{thm:main}.
\begin{enumerate}
\item Handle $P=0$ as in Section~\ref{sec:intro}. Find a principal support
by Section~\ref{sec:support}. If $d=n$, return $P$ and, if requested,
$I_n$. Otherwise put the support first as in
\eqref{eq:return} and solve $GX=C$ in this order. Set $F_0=\ctr(X)$ and $i=1$.
\item If $F_{i-1}=0$, go to step 4. Otherwise choose a row of maximum
fractionality $q_i$ by \eqref{eq:frac} and write it as $a/q_i$.
\item Obtain $A_i,B_i,c_i$ from Lemma~\ref{lem:pivot}. Compute
\[
 H_i=\ctr(F_{i-1}A_i),\quad y_i=\ctr(H_ic_i),\quad
 F_i=\ctr(F_{i-1}+H_iB_i).
\]
Keep the pivot coordinate and $y_i$. Retain $(q_i,A_i,B_i,c_i)$ only if $U$ is
requested. Increment $i$ and repeat step 2.
\item Append the unused unit columns and apply the shifts of
Section~\ref{sec:round} to obtain $Y,\wh Y$. Compute
$Q=\rnd(\wh Y\tr G\wh Y)$. If only $Q$ is required, return it.
\item Compute $S=\rnd(G\wh Y)$. Form $\Tc,\Ec$ from the pivot records
and solve \eqref{eq:jointone} by Section~\ref{sec:costone}.
Set $U\tr=\binom{H}{Z_{\mathrm c}}$.
Return $Q$ and $U\Pi\tr$ in the original coordinate order.
\end{enumerate}
\end{procedure}

\paragraph{Recovering the transformation now or later.}
The choice of output affects only the records kept and the stopping
point. Steps 2 and 3 depend on $F_{i-1}$ alone. Step 4 depends on the
quotient vectors and $G$. With the same support and tie rules, both
runs therefore produce the same $Y$ and $Q$. A run that stops at
step 4 can save the ordered support and exact $Y$ for a later lift
by Algorithm~\ref{alg:split}.

For immediate recovery of $U$, each pivot record consists of $O(r)$ integers of
$O(\log(2q_i))$ bits and a coordinate index. The total length of these records is
$O(r(s+\log\Delta)+s\log(2n))=O(nd\ell)$ bits. This estimate concerns the records
alone. The explicit output and the working arrays in the joint solves can be
larger.

\Needspace{5\baselineskip}
\subsection{Two interacting pivots}\label{sec:interact}
Let $P=M\tr M$ and take the first two indices as support, where
\[
 M=\begin{pmatrix}4&0&1&1\\0&3&1&0\end{pmatrix},\qquad
 G=\diag(16,9),\qquad X=\begin{pmatrix}1/4&1/4\\1/3&0\end{pmatrix}.
\]
The first row has order four. Its update gives a second row $(1/3,-1/3)$ after
centering. The two pivots have $A_1=A_2=e_1$, $c_1=c_2=1$, $B_1=(3,-1)$ and
$B_2=(2,1)$. Here $\Delta=12$. The first block row of
\eqref{eq:jointone} gives
\[
 \Tc=\begin{pmatrix}1&-3\\0&1\end{pmatrix},\qquad
 R_{\mathrm c}=\begin{pmatrix}9&2&1&3\\2&1&0&1\end{pmatrix}.
\]
The first pivot acts on the direction used by the second, so
$Z_2=4e_1$. The second block row gives
\[
 K=\begin{pmatrix}12&3\\0&1\end{pmatrix},\qquad
 V=\begin{pmatrix}1&4\\0&0\end{pmatrix}.
\]
The final block row determines the remaining coefficients. In full,
\[
 U=\begin{pmatrix}-3&-4&12&0\\-1&-1&3&1\\0&0&1&0\\-1&-1&4&0\end{pmatrix},
 \qquad MU\tr=\begin{pmatrix}0&0&1&0\\0&0&1&1\end{pmatrix},\qquad
 Q=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
\]

\Needspace{7\baselineskip}
\section{Lifting by integer relations}\label{sec:alt}
Suppose we know the quotient basis $Y$ but have no record of
how it was chosen. The row lattice
\[
 \mathcal D=\ZZ^{1\times r}+\row_{\ZZ}(X)
\]
determines the homogeneous solutions. Here $\row_{\ZZ}(X)$ denotes
the integer span of the rows of $X$. With $Y$ it also determines
a particular solution of $XV\equiv Y\pmod 1$. Because the row
elimination depends only on $X$, we can reuse its output for
any admissible $Y$ on the same ordered support.

Algorithm~\ref{alg:split} can take an ordered principal support
and an exact column basis $Y$ of $\Gamma$ as additional input.
We assume that $Y$ is given in reduced fractions, that its
rows are in support order and that
\begin{equation}\label{eq:saved}
 \size Y\le1,\qquad \size{Y\tr GY}\le d\size P .
\end{equation}
Every basis produced by Section~\ref{sec:round} meets these
conditions. For a supplied basis we take them as hypotheses.
Cauchy--Schwarz then gives $\size S\le\sqrt d\,\size P$.
We keep the columns of $Y$ in the supplied order and make no
shifts. In particular, $Y$ need not be triangular.

\Needspace{6\baselineskip}
\subsection{Elimination with B\'ezout coefficients}\label{sec:bezout}
Starting from $P$ alone, we first eliminate on the columns of $X$
to obtain $Y$. We then apply the same elimination rule to the rows
of $X$. With a supplied basis we need only the row elimination.

Use the centered generators $v_1,\ldots,v_m$ and the maximizing coordinate $u$ of
Section~\ref{sec:first}. For $q=q(u)>1$, put $a_j=q(v_j)_u$. Choose
\begin{equation}\label{eq:bez}
 0\le\beta_j<q,\qquad
 \sum_j\beta_j a_j\equiv1\pmod q,\qquad
 p=\ctr\Bigl(\sum_j\beta_j v_j\Bigr).
\end{equation}
For definiteness, start at $g_0=q$. At step $j$ express $g_j=\gcd(g_{j-1},a_j)$ as
$\alpha_jg_{j-1}+\gamma_j a_j$, choosing $0\le\gamma_j<g_{j-1}/g_j$. Since
$g_m=1$, backward substitution gives $\beta_j=\gamma_j\prod_{k>j}\alpha_k\bmod q$.
Such a $\gamma_j$ exists because $a_j/g_j$ is invertible modulo
$g_{j-1}/g_j$ when the modulus exceeds one. For modulus one take
$\gamma_j=0$. Reduce the successive products modulo $q$.

Record $p$ as the next basis vector. For the next step use
\begin{equation}\label{eq:residual}
 v'_j=\ctr(v_j-a_jp)\quad(1\le j\le m),\qquad v'_{m+1}=\ctr(qp).
\end{equation}
All have zero $u$-coordinate modulo one. Conversely, if $\sum_j z_ja_j=tq$ for
$z_j,t\in\ZZ$, then
\[
 \sum_j z_jv_j\equiv\sum_j z_jv'_j+t v'_{m+1}\pmod1 .
\]
It follows that the vectors in \eqref{eq:residual} generate all of
\eqref{eq:commonkernel}. The appended vector can be essential.
For the single generator $(1/5,1/3)$, the first pivot has
$q=5$ and $v'_1=0$. The new vector $v'_2=(0,-1/3)$ alone
generates the remaining group of order three.

Stop when all generators are integral. Append unit vectors for the
unused coordinates in increasing order. Proposition~\ref{lem:elim}
gives a triangular basis in pivot order. In the column pass we
apply the shifts of Section~\ref{sec:round} and restore the rows to
support order. In the row pass we retain the centered pivot vectors.

\Needspace{5\baselineskip}
\subsection{The row lattice and bounded representatives}
The key to controlling the lift is to apply
Proposition~\ref{lem:elim} to the transposed generators, then
transpose the resulting basis back. Place the complementary coordinates in
pivot order by permuting
the columns of $X$ and $C$ together. Let $D$ be the resulting
upper triangular row basis of $\mathcal D$. In this section $s$
counts the nontrivial row pivots and $q_i$ denotes their orders.
Set $q_i=1$ for $i>s$. Then $D_{ii}=1/q_i$, $|D_{ij}|\le1/2$
for $j>i$, and the last $r-s$ rows are unit rows.

\paragraph{The homogeneous solutions.}
We show that $K=D^{-1}$ is a column basis of $\Lambda$. A vector
$z\in\QQ^r$ satisfies $Dz\in\ZZ^r$ exactly when every row of
$\mathcal D$ pairs integrally with $z$. Testing this condition on
the rows of $I_r$ and $X$ gives $z\in\ZZ^r$ and $Xz\in\ZZ^d$.
Thus $D^{-1}\ZZ^r=\Lambda$. In particular, $K$ is integral and
\[
 \det K=[\ZZ^r:\Lambda]=\Delta=\prod_{i=1}^s q_i .
\]
Thus the two passes have the same product of pivot orders, even
when their individual orders differ.

\paragraph{Particular solutions.}
Each pivot row is an integral combination of the original rows
modulo one. Hence some integral matrix $L$ satisfies
\begin{equation}\label{eq:label}
 D\equiv LX\pmod1,\qquad L\in\ZZ^{r\times d},\qquad L_{i,:}=0\ \ (i>s).
\end{equation}
We use $L$ only in the proof. Define
\begin{equation}\label{eq:KW}
 W=\ctr(LY),\qquad V=KW .
\end{equation}
To see why $W$ encodes the right cosets, write $Y=A_0+XV_0$
as in Proposition~\ref{lem:finite}. Then $LY\equiv DV_0\pmod1$.
In particular, $W$ is independent of the choice of $L$.
Write $W=DV_0+J_0$ with $J_0$ integral. Then
$V=V_0+KJ_0$ is integral and $XV\equiv Y\pmod1$, since $XK$
is integral.

\paragraph{Column sums.}
Fix a column $v=V_{:,j}$. The last $r-s$ entries of $v$ vanish,
since $Dv=W_{:,j}$ and the last $r-s$ rows of $W$ are zero.
Set $f_i=1+\sum_{k=i}^r|v_k|$, so $f_{s+1}=1$. For $i\le s$ the
$i$th row of $Dv=W_{:,j}$ gives
\[
 |v_i|\le(q_i/2)f_{i+1},\qquad
 f_i\le(1+q_i/2)f_{i+1}\le q_i f_{i+1}.
\]
Iteration yields $f_1\le\prod_{i=1}^s q_i=\Delta$, proving
$\colnorm{V}\le\Delta-1$. For column $j$ of $K$, start with the
diagonal entry $q_j$ and zeros below it. Each earlier nonunit row
of $DK=I_r$ increases the sum of absolute values by a factor of
at most $1+q_i/2\le q_i$. Unit rows add zero. Consequently
$\colnorm{K}\le\Delta$, as required by Lemma~\ref{lem:lift}.

\Needspace{5\baselineskip}
\subsection{Recovering the fractional parts}\label{sec:res}
The matrix $L$ records how each pivot row depends on the original
rows of $X$. We need only the fractional parts of $LG^{-1}$ and
$LY$. We recover both from the equations for the pivots, without
forming $L$.

\paragraph{Equations for the pivot rows.}
Label the initial rows by $1,\ldots,d$ and the row appended at
pivot $k$ by $d+k$. Write $a_{ij}$ and $\beta_{ij}$ for the
coefficients at step $i$ in \eqref{eq:bez}. To encode both types
of update in \eqref{eq:residual}, set
\begin{equation}\label{eq:correction}
 c_{kj}=\begin{cases}
 a_{kj}& j<d+k,\\
 -q_k& j=d+k,\\
 0& j>d+k .
 \end{cases}
\end{equation}
Write $D_{\mathrm p}$ for the first $s$ rows of $D$.
Let $\Trw$ be unit lower triangular of order $s$ and let
$\Er\in\ZZ^{s\times d}$. The subscript $\mathrm r$ refers to
the row pass. Define
\begin{equation}\label{eq:TE}
 (\Trw)_{ik}=\sum_{j=1}^{d+i-1}\beta_{ij}c_{kj}\quad(k<i),
 \qquad (\Er)_{ij}=\beta_{ij}\quad(j\le d).
\end{equation}
Then
\begin{equation}\label{eq:Drel}
 \Trw D_{\mathrm p}\equiv\Er X\pmod1,\quad
 |(\Trw)_{ik}|\le n q_iq_k\quad(k<i),\quad |(\Er)_{ij}|<q_i.
\end{equation}
Indeed, set $x_j=X_{j,:}$ for $j\le d$ and $x_j=0$ for $j>d$.
Immediately before step $i$, the row labeled $j$ equals
$x_j-\sum_{k<i}c_{kj}D_{k,:}$ modulo one. The coefficient $-q_k$
in \eqref{eq:correction} accounts for the appended row $q_kD_{k,:}$.
Taking the combination with coefficients $\beta_{ij}$ proves the
congruence. The bounds follow from $d+i-1\le n$.

\paragraph{An exact system with two groups of right-hand sides.}
Set $J=G^{-1}$. Use $S=GY$ to encode the prescribed or computed
basis by short integers. Solve
\begin{equation}\label{eq:tri}
 \begin{pmatrix}G&0\\-\Er&\Trw\end{pmatrix}
 \binom{R_0}{R_1}=\binom{[\,I_d\ S\,]}{0}.
\end{equation}
The top block gives $R_0=[\,J\ Y\,]$ exactly. Append $r-s$ zero
rows to $R_1$ to obtain $\overline R_1$. Center its entries
in $(-1/2,1/2]$ and put
\begin{equation}\label{eq:center}
 [\,\Theta\ W\,]=\ctr(\overline R_1),\qquad \lift=\Theta G .
\end{equation}
For an entry $a/b$ with $b>0$, take $z=a\bmod b$ in $[0,b)$.
Use $z/b$ for $2z\le b$ and $(z-b)/b$ otherwise. This rule
keeps a positive tie. When $s=0$ simply set $\Theta=W=0$.

\begin{prop}[Recovery of the centered representatives]\label{prop:res}
The matrix $W$ in \eqref{eq:center} equals the one in \eqref{eq:KW}. Moreover
$\lift$ is integral and
\[
 \size{\lift}\le d\size P/2,\qquad \lift X\equiv D\pmod1,\qquad\ctr(\lift Y)=W .
\]
\end{prop}
\begin{proof}
Append $r-s$ zero rows to $\Trw^{-1}\Er$ to define $L$.
Unit triangularity makes $L$ integral, and \eqref{eq:Drel} implies
\eqref{eq:label}. The second block row of \eqref{eq:tri} gives
\[
 \overline R_1=[\,LJ\ LY\,].
\]
Thus $\Theta=\ctr(LJ)$ and $W=\ctr(LY)$. The latter is independent
of the choice of $L$ by \eqref{eq:KW}. Since $Z_0=LJ-\Theta$ is
integral, multiplying by $G,C,S$ gives
\[
 \lift=L-Z_0G,\qquad \lift X=LX-Z_0C,\qquad \lift Y=LY-Z_0S.
\]
The first identity proves integrality of $\lift$. Since $C$ and
$S$ are integral, the other two preserve both congruences. Finally,
$\size{\lift}=\size{\Theta G}\le d\size P/2$ since
$\size\Theta\le1/2$.
\end{proof}

\Needspace{5\baselineskip}
\subsection{The final integral system}\label{sec:final}
The purpose of centering is to replace the possibly large
coefficients of $L$ by short integers in the final solve. Define
\[
 C_0=D-\Theta C,\qquad S_0=W-\Theta S.
\]
Both matrices are integral by Proposition~\ref{prop:res}, since
$\Theta C=\lift X$ and $\Theta S=\lift Y$. To enforce the quotient
and the row relations simultaneously, solve
\begin{equation}\label{eq:short}
 \underbrace{\begin{pmatrix}G&C\\-\lift&C_0\end{pmatrix}}_{M}U\tr
 =\underbrace{\begin{pmatrix}0&S\\I_r&S_0\end{pmatrix}}_{N}.
\end{equation}
Adding $\Theta$ times the first block row to the second gives
$[\,0\ D\,]$ on the left and $[\,I_r\ W\,]$ on the right.
It follows that $\det M=\det G/\Delta\ne0$. The two equations are
\[
 \Phi U\tr=[\,0\ Y\,],\qquad [\,0\ D\,]U\tr=[\,I_r\ W\,].
\]
The second fixes the lower block of $U\tr$ as
$[\,D^{-1}\ D^{-1}W\,]=[\,K\ V\,]$. The first then fixes the upper
block as $[\,-XK\ \ Y-XV\,]$. Thus the single solve
\eqref{eq:short} yields exactly \eqref{eq:direct}, without forming
$XV$ or $XK$.

\Needspace{17\baselineskip}
\begin{prop}[Size and cost of the final system]\label{lem:recovery}
Given the centered matrices $\Theta,W$ in reduced fractions,
we can recover $\lift,C_0,S_0$ in $\cost(n^2d\ell)$ bit operations.
All entries of $M,N$ have $O(\ell)$ bits.
\end{prop}
\begin{proof}
Each entry of $D$ has denominator dividing $\det G$ by
\eqref{eq:label} and $X=G^{-1}C$. The same holds for $\Theta,W$
by \eqref{eq:center} and $\overline R_1=LJ[\,I_d\ S\,]$.
Since $D,\Theta,W$ have entries of magnitude at most one, each
reduced fraction has $O(d\ell)$ bits. By $\size\Theta,\size W\le1/2$ and Proposition~\ref{lem:small},
\[
 \size{C_0}\le 1+d\size{P}/2,\qquad
 \size{S_0}\le(1+d\sqrt d\,\size{P})/2 .
\]
Apply \eqref{eq:precision} to the already centered matrices $\Theta,W$ and to $D$.
Recover the integer targets by
\begin{align*}
 \lift&=\rnd(\wh\Theta G),&
 C_0&=\rnd(\wh D-\wh\Theta C),&
 S_0&=\rnd(\wh W-\wh\Theta S).
\end{align*}
The absolute error in each entry before rounding is at most
$(1+d\sqrt d\,\size P)u_0\le1/16$. Dyadic conversion takes
$O(n^2)$ operations on $O(d\ell)$-bit fractions.
After scaling by $2^{p_0}$, the three products take $O(n^2d)$
operations on $O(\ell)$-bit integers. This proves the bound.
\end{proof}

Exact centering must precede approximation. Section~\ref{sec:half}
illustrates the risk near a half-integer. For a supplied $Y$, we
compute $\wh Y$ from \eqref{eq:precision} and recover $S,Q$ by the
same rounding bounds as in Proposition~\ref{lem:small}.

\begin{procedure}{alg:split}{Lifting by integer relations}
\textit{Input.} A symmetric matrix $P\in\ZZ^{n\times n}$ with $P\succeq0$.
One may request $Q$ alone. For $0<d<n$ one may supply an ordered support and a basis $Y$
satisfying \eqref{eq:saved}.\\
\textit{Output.} $Q$ and, if requested, $U$ as in Theorem~\ref{thm:main}. For a lift in support order,
$\Phi U\tr=[\,0\ Y\,]$ for the chosen basis $Y$.
\begin{enumerate}
\item Handle $P=0$ as in Section~\ref{sec:intro}. Use the supplied
support or find one by Section~\ref{sec:support}. If $d=n$, return
$P,I_n$. Otherwise put the support first as in \eqref{eq:return}
and solve $GX=C$.
\item If no basis is supplied, apply \eqref{eq:bez}--\eqref{eq:residual}
to the columns of $X$, complete the basis and apply the shifts in
Section~\ref{sec:round}. Otherwise keep $Y$ and approximate it by
\eqref{eq:precision}. Compute $Q=\rnd(\wh Y\tr G\wh Y)$ and
$S=\rnd(G\wh Y)$. If only $Q$ is required, return it.
\item Apply \eqref{eq:bez}--\eqref{eq:residual} to the rows of $X$.
Permute the columns of $C$ and $X$ into the new pivot order.
Complete the pivot rows with the unused unit rows to form $D$.
Construct $\Trw,\Er$ by \eqref{eq:correction}--\eqref{eq:TE}.
\item Solve \eqref{eq:tri}, append zero rows to $R_1$ and center
exactly as in \eqref{eq:center}.
\item Recover $\lift,C_0,S_0$ by Proposition~\ref{lem:recovery}.
Solve \eqref{eq:short} as described in Section~\ref{sec:costtwo}
and return $Q$ and $U\Pi\tr$, incorporating the permutation
from step~3 in $\Pi$.
\end{enumerate}
\end{procedure}

\paragraph{The case of integral $X$.}
If $X$ is integral then $\Gamma=\ZZ^d$ and $\Lambda=\ZZ^r$.
Neither pass encounters a nontrivial pivot. Thus $D=I_r$,
$W=0$ and $\lift=0$. When only $P$ is given, both algorithms take $Y=I_d$. In
support order the answer is
\[
 U\tr=\begin{pmatrix}-X&I_d\\I_r&0\end{pmatrix}.
\]
Supplying a basis satisfying \eqref{eq:saved} to
Algorithm~\ref{alg:split} replaces the upper right block by $Y$.
The basis of the radical stays the same.

\Needspace{10\baselineskip}
\section{Comparing the two constructions}\label{sec:compare}
The two algorithms make different commitments at a pivot.
Algorithm~\ref{alg:one} chooses a quotient vector and a lift together.
Algorithm~\ref{alg:split} can postpone the choice of a lift until it
knows which quotient basis the application requires.

\paragraph{Column records.}
Each triple $(A_i,B_i,c_i)$ fixes both the preimage $K_{i-1}t_i$
of the new quotient vector and the restriction $K_i=K_{i-1}R_i$ on
subsequent choices. Equation~\eqref{eq:jointone} combines these decisions
to recover all of $U\tr$ in one system.

\paragraph{Row records.}
The row pass determines $D$ independently of $Y$. Equation~\eqref{eq:tri}
recovers $LJ$ and $LY$ for one choice of $L$. Centering gives
$\Theta,W$, which determine the short coefficients of \eqref{eq:short}.
The method requires no record of how $Y$ was constructed.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Data and linear systems needed to compute $Q$ and $U$ from $P$.}\label{tab:choices}
\small\renewcommand{\arraystretch}{1.21}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Computation & Algorithm~\ref{alg:one} & Algorithm~\ref{alg:split}\\
\midrule
Passes starting from $P$ & Columns of $X$ & Columns, then rows of $X$\\
Data for the lift & Column pivot factors & Row pivot equations\\
Triangular block & $\Tc$ (upper) & $\Trw$ (lower)\\
Order of this block & $k=\sum_i k_i\le3d$ & $s\le r$\\
Joint system & \eqref{eq:jointone}, $n$ right-hand sides & \eqref{eq:tri}, $2d$ right-hand sides\\
Recovered directly & $U\tr$ & $[\,J\ Y\,]$ and $[\,LJ\ LY\,]$\\
Further computation & None & Center and solve \eqref{eq:short}\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\Needspace{9\baselineskip}
\subsection{Which coordinates are preserved?}\label{sec:transition}
Fix the support and undo all internal permutations. Let
$(Y_a,Q_a,U_a)$ and $(Y_b,Q_b,U_b)$ be two outputs in these
coordinates. There is a unique $\Omega\in\GL_d(\ZZ)$ with
$Y_b=Y_a\Omega$. Then $Q_b=\Omega\tr Q_a\Omega$ and
\begin{equation}\label{eq:transition}
 U_b\tr=U_a\tr\begin{pmatrix}\Psi&\Xi\\0&\Omega\end{pmatrix},
 \qquad \Psi\in\GL_r(\ZZ),\quad \Xi\in\ZZ^{r\times d}.
\end{equation}
Indeed, $[\,0\ Y_a\,]U_a^{-\mathsf T}U_b\tr=\Phi U_b\tr
=[\,0\ Y_b\,]$. Since $Y_a$ is invertible, this fixes the
lower block row as $[\,0\ \Omega\,]$. The upper left block
$\Psi$ is unimodular by taking determinants.

Equation~\eqref{eq:transition} sends coordinates $y_b$ to
$y_a=\Omega y_b$. For $Y_a=Y_b$ we have $\Omega=I_d$. The matrix $\Psi$ changes
the basis of the radical and $\Xi$ adds radical vectors to the lifts.
For each $y$ the coset in \eqref{eq:fiber} is unchanged.
Equality $Q_a=Q_b$ alone allows any integral isometry $\Omega$ of
$Q_a$, which can change the coordinates of a representation.

\Needspace{13\baselineskip}
\subsection{An input on which the quotient bases differ}
Let $P=M\tr M$, take the first two indices as support and write
\[
 M=\begin{pmatrix}5&0&2&1\\0&3&1&1\end{pmatrix},\qquad
 X=\begin{pmatrix}2/5&1/5\\1/3&1/3\end{pmatrix}.
\]
Both algorithms start with the pivot row $(2,1)/5$.
Algorithm~\ref{alg:one} takes $t=(-2,0)\tr$, whereas
Algorithm~\ref{alg:split} uses $\beta=(3,0)\tr$ in \eqref{eq:bez}.
Both choices give $1/5$ modulo one in the first coordinate.
Their second coordinates, $-2/3$ and $1$, center to $1/3$ and $0$.
Using superscripts to identify the algorithms, we obtain
\[
 Y^{(2)}=\diag(1/5,1/3),\qquad
 Y^{(1)}=Y^{(2)}\begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
 Q^{(2)}=I_2,\quad Q^{(1)}=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
\]
The vector $Y^{(1)}e_1=Y^{(2)}(1,1)\tr$ has squared length $2$.
Its coordinates are $e_1$ in the first basis and $(1,1)\tr$ in
the second. Reusing $e_1$ with $Q^{(2)}$ would give squared
length $1$. Supplying $Y^{(1)}$ to Algorithm~\ref{alg:split}
preserves the coordinate $e_1$ and returns $Q^{(1)}$.
Section~\ref{sec:same} illustrates the complementary case in
which the quotient bases agree and the transformations differ.

\paragraph{Choosing a method.}
When starting from $P$ alone, Algorithm~\ref{alg:one} needs only
one elimination pass for both outputs. If $Q$ suffices for the
moment, one can stop after the shifts and save the ordered support
and exact $Y$. To recover $U$ later, one may replay the deterministic
pivots or give the saved basis to Algorithm~\ref{alg:split}. The
latter also works for a basis constructed by another method, provided
it satisfies \eqref{eq:saved}.

If only $Q$ is required, Corollary~\ref{cor:onlyq} gives a smaller
bound for Algorithm~\ref{alg:split} when the rank is small.
For both outputs the two algorithms have the same bit bound.
Their practical running times may differ because the number of row
pivots can be much larger than the number of column pivots.

\Needspace{10\baselineskip}

\section{Deterministic bit complexity}\label{sec:cost}
The systems \eqref{eq:jointone} and \eqref{eq:tri} have a useful
feature. A pivot of large order can make a whole row and column
expensive, but the sum of the bit lengths of the orders is small.
We exploit this by expanding both rows and columns. The resulting
matrices have short entries, and their inverses contain the desired
solutions as submatrices. This gives the cubic bound directly.
To obtain the dependence on $d$, we also group the output columns
and adjust the digit length to the number of pivots.

We count bit operations. Multiplication, division with remainder
and the extended gcd of $b$-bit integers each cost $\cost(b)$
with fast integer arithmetic~\cite{BZ}.

\Needspace{6\baselineskip}
\subsection{Two-sided partial linearization}\label{sec:arithmetic}
By \cite[Theorem~1]{LiInv}, a nonsingular integer matrix of order $N$
with $O(p)$-bit entries can be inverted deterministically in
$\cost(N^3(p+\log(2N)))$ bit operations, with the entries of the
inverse in lowest terms. We extend this estimate to matrices whose
entry lengths depend on both indices. The construction uses the
digit equations of one-sided partial linearization
\cite[Section~2.2]{ZW} on both sides of the matrix.

\begin{lemma}[Two-sided partial linearization]\label{lem:product}
Let $M\in\ZZ^{N\times N}$ be nonsingular, $\lambda=2^p$ with
$p\ge1$, and $w_1,\ldots,w_N$ positive integers. Suppose
\[
 |M_{ij}|<\lambda^{w_i+w_j-1},\qquad v=\sum_{i=1}^N w_i .
\]
Then $M^{-1}$ is a submatrix of the inverse of an integer matrix
of order $2v-N$ with entries of magnitude at most $\lambda$.
Computing $M^{-1}$ costs $\cost(v^3(p+\log(2v)))$ deterministic
bit operations.
\end{lemma}
\begin{proof}
Partition the $v$ coordinates into blocks of lengths $w_i$.
Let $R\in\ZZ^{N\times v}$ have row $i$ equal to
$(1,\lambda,\ldots,\lambda^{w_i-1})$ on block $i$ and zero elsewhere.
Let $E$ select the first coordinate of each block. Thus $ER\tr=I_N$.
We first construct $F\in\ZZ^{v\times v}$ with
\begin{equation}\label{eq:digits}
                 M=RFR\tr,\qquad \size F<\lambda .
\end{equation}
Give each digit of $|M_{ij}|$ the sign of $M_{ij}$.
Place digit $k$, counting from zero, at position $(a,k-a)$
in block $(i,j)$ of $F$, where $a=\min(k,w_i-1)$.
Both positions fit because $k\le w_i+w_j-2$. Their sum is $k$,
so distinct digits occupy distinct positions and receive the
correct powers of $\lambda$. Set all other entries to zero.
Splitting the binary representations and filling $F$ costs
$\cost(v^2p)$ bit operations.

Write $e_{i,a}$ for the coordinate vector at position $a$ of
block $i$. Make a matrix $D_\lambda$ with one row
$e_{i,a+1}\tr-\lambda e_{i,a}\tr$ for every consecutive pair
in each block. The equations $D_\lambda z=0$ determine each
block of $z$ from its first entry. Hence $\ker D_\lambda$
over $\QQ$ is the image of $R\tr$ and $D_\lambda$ has full
row rank $v-N$. Consider
\[
 \mathcal A=\begin{pmatrix}F&D_\lambda\tr\\D_\lambda&0\end{pmatrix},
 \qquad \mathcal A\binom{z}{y}=\binom{E\tr b}{0}.
\]
The lower block gives $z=R\tr x$ with $x=Ez$. Premultiplying
the upper block by $R$ yields $Mx=b$ by \eqref{eq:digits}.
When $b=0$, nonsingularity of $M$ gives $x=z=0$, and full row
rank of $D_\lambda$ then gives $y=0$. Thus $\mathcal A$ is
nonsingular and
\[
       M^{-1}=E(\mathcal A^{-1})_{1:v,1:v}E\tr .
\]
Both selections simply copy entries. Applying the inversion
bound to $\mathcal A$ proves the claim.
\end{proof}

\paragraph{Including the right-hand sides.}
For any nonsingular $L$ and conformable $B$, the identity
\begin{equation}\label{eq:block-inverse}
  \begin{pmatrix}L&-B\\0&I\end{pmatrix}^{-1}
    =\begin{pmatrix}L^{-1}&L^{-1}B\\0&I\end{pmatrix}
\end{equation}
reduces an exact solve to one inversion. We assign widths to
all indices of the augmented matrix, including the columns of
$B$. In \eqref{eq:jointone}, for instance, retaining the equation
for $Z_{\mathrm c}$ keeps $CZ_{\mathrm c}$ off the right-hand side.

\Needspace{6\baselineskip}
\subsection{Finding the principal support}\label{sec:support}
The column rank profile of a matrix lists, in order, those indices
at which the rank of the column prefix increases. Both algorithms
use this profile of $P$ unless the support is supplied.

\begin{prop}[Rank and principal support]\label{prop:support}
For nonzero $P$, the column rank profile is a principal support.
It and $d$ can be computed deterministically in
$\cost((n^2+nd^2)\ell)$ bit operations without knowing $d$.
\end{prop}
\begin{proof}
For any ordered subset $I$,
$\ker P_{I,I}=\ker P_{:,I}$. Indeed,
$x\tr P_{I,I}x=0$ implies $P_{:,I}x=0$ by positive
semidefiniteness. In particular the principal block on any
independent set of columns is positive definite.

Build a balanced binary tree of contiguous index intervals. A leaf
retains its index $i$ precisely when $P_{ii}>0$. At a parent,
concatenate the two retained lists in order to obtain $I$.
When $I$ is nonempty, compute the column rank profile of
$P_{I,I}$ by \cite[Theorem~3]{LiQR}, retaining the corresponding
indices of $I$. The kernel identity preserves all dependencies
among the candidate columns. Each index discarded by a child
already depends on earlier columns retained by that child, even
after the other interval is included. Induction therefore gives
the profile at the root. Its length is $d$.

At a node with $a=|I|$ candidates, the profile computation costs
$\cost(a^3\ell)$ bit operations. Each child retains at most $d$
indices, so $a\le2d$. The candidate lists at each depth are
disjoint. Consequently $\sum a^3\le4d^2\sum a\le4nd^2$ per depth.
There are $O(\log(2n))$ depths, and the initial input scan costs
$O(n^2\ell)$.
\end{proof}

\paragraph{Initial solve.}
For $0<d<n$, compute $X$ and, when needed, $J=G^{-1}$ by solving
$G[\,J\ X\,]=[\,I_d\ C\,]$ in groups of at most $d$ columns.
Each use of \eqref{eq:block-inverse} has order at most $2d$
and $O(\ell)$-bit entries. The total cost is $\cost(nd^2\ell)$.
By Cramer's rule every numerator and denominator has $O(d\ell)$
bits. Thus reducing $X$ modulo one and centering it fits the
same bound. For a supplied basis $Y$, the denominator of every
entry divides $\det G$ because $Y=JS$ and $S$ is integral.
With $\size Y\le1$, reading and approximating $Y$ in reduced
fractions costs $\cost(d^3\ell)$.

\Needspace{6\baselineskip}
\subsection{Elimination and the cost of the pivot records}\label{sec:passcost}
In any one pass, let $q_1,\ldots,q_s$ be its nontrivial pivot orders
and put $b_i=\lceil\log(2q_i)\rceil$. Sections~\ref{sec:one}
and~\ref{sec:alt} give $\prod_iq_i=\Delta$. Each $q_i\ge2$, so
\begin{equation}\label{eq:sum}
 s\le\log\Delta,\qquad
 \sum_i b_i\le2s+\log\Delta\le3\log\Delta
 \le (3d/2)\log\size P=O(d\ell).
\end{equation}
The estimate for $s$ matters when the row pass has more than $d$ pivots.

\paragraph{Arithmetic at a pivot.}
At step $i$ the least common denominator of each active coordinate
is at most $q_i$ by maximality. It need not divide $q_i$.
For each coordinate separately, compute its common denominator,
put the entries over that denominator and form the required
combinations of numerators modulo it. Center the results and
reduce to lowest terms before the next scan. Each scalar
operation thus uses $O(b_i)$-bit integers apart from indices.

In Algorithm~\ref{alg:one}, Lemma~\ref{lem:pivot} costs
$\cost(n^2b_i)$. The product $F_{i-1}A_i$ has at most three
columns, and the products by $B_i$ and $c_i$ have inner dimension
at most three. These updates fit the same bound.
In Algorithm~\ref{alg:split}, the number of generators stays
at most $n$ by \eqref{eq:residual}. In the gcd chain for
\eqref{eq:bez}, the chosen range of $\gamma_j$ gives
$|\alpha_j|\le1+|a_j|/g_j$. The chain and the backward substitution
modulo $q_i$ cost $\cost(nb_i)$. For $a$ coordinates, the scan,
combination and residuals cost $\cost(anb_i)$. Here $a=d$ in
the column pass and $a=r$ in the row pass. By \eqref{eq:sum},
each pass costs at most $\cost(n^2d\ell)$ including the final scan,
and the column pass of Algorithm~\ref{alg:split} costs only
$\cost(nd^2\ell)$.

\paragraph{Shifts and rounding.}
For each column in Section~\ref{sec:round}, maintain $Gw$ and
$w\tr Gw$. After adding $xe_j$ to $w$, the latter increases by
$2x(Gw)_j+x^2G_{jj}$ and the former by $xG_{:,j}$. This takes
$O(d^3)$ scalar operations in total. All fractions read from
the pass have $O(d\ell)$ bits by \eqref{eq:sum}. After dyadic
conversion and scaling, the updates and final products for $Q,S$
use $O(\ell)$-bit integers. The cost including conversion is
$\cost(d^3\ell)$.

\begin{corollary}[Computing the form alone]\label{cor:onlyq}
Given $P$, the positive definite form $Q$ of
Algorithm~\ref{alg:split} can be computed deterministically in
$\cost((n^2+nd^2)\ell)$ bit operations.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:support}, solve for $X$, and stop after
the column pass, shifts and rounding. The preceding bounds include
these operations. For $P=0$ or $d=n$, the scan or rank test suffices.
\end{proof}

\paragraph{Triangular coefficients.}
For $j<i$ the block $(\Tc)_{ji}=-B_jA_i$ uses at most nine
inner products of length $r$ and satisfies
$\size{(\Tc)_{ji}}\le n q_jq_i$. Equations~\eqref{eq:TE}
and~\eqref{eq:Drel} give the same estimate for the corresponding
entries of $\Trw$ with the row pivot orders. For either pass the
cost of forming the blocks is at most
\[
 \cost\left(n\sum_{j<i}(b_i+b_j+\log(2n))\right)
 \subseteq\cost(n^2d\ell)
\]
by \eqref{eq:sum} and $s\le n$, with $\log(2n)$ absorbed in the
polylogarithmic factors.

\Needspace{6\baselineskip}
\subsection{The cubic bound for both lifts}\label{sec:triangular}
First take $\lambda=2^{c\ell}$ for a sufficiently large absolute
integer $c$. In \eqref{eq:jointone} and \eqref{eq:tri}, assign
width one to all indices except those of the triangular block.
For each pivot $i$ assign its indices width
\begin{equation}\label{eq:width}
 w_i=1+\lceil\log_\lambda q_i\rceil,\qquad
 \sum_i w_i\le2s+\log_\lambda\Delta=O(n).
\end{equation}
The width occurs $k_i\le3$ times in $\Tc$ and once in $\Trw$.
As $\lambda>n$, each triangular coefficient of magnitude at most
$nq_iq_j$ is strictly smaller in magnitude than
$\lambda^{w_i+w_j-1}$. By \eqref{eq:local} and \eqref{eq:Drel},
the blocks $A_i,B_i,c_i$ and row $i$ of $\Er$ have entries
of magnitude at most $q_i$. Thus their single pivot index suffices,
including for coefficients on the right of \eqref{eq:jointone}.
The remaining entries fit one digit.

Lemma~\ref{lem:product} and \eqref{eq:block-inverse} now give
a cost of $\cost(n^3\ell)$ for either system. The entries returned
have $O(n\ell)$-bit numerators and denominators by Hadamard's
bound on minors of the expanded matrix. In Algorithm~\ref{alg:split},
exact centering and Proposition~\ref{lem:recovery} yield
\eqref{eq:short}, whose coefficients and right-hand sides all fit
one digit. One more block inversion gives $U\tr$ within the same
cubic bound. We next refine both costs to $\cost(n^2d\ell)$.

\Needspace{6\baselineskip}
\subsection{Recovering the column-pass lift in blocks}\label{sec:costone}
Algorithm~\ref{alg:one} has at most $d$ pivots and $k\le3d$.
We can therefore keep the entire triangular block while computing
only a few rows and columns of the output at a time.
First form $CA$ by ordinary dot products. Since
$\size{CA_i}\le r\size P q_i$, this takes
\[
 \cost\left(dr\sum_i k_i(\ell+b_i)\right)
 \subseteq\cost(nd^2\ell).
\]
Put $F_{\mathrm c}=[\,B\ \Ec\,]$ and $P_0=[\,I_r\ 0\,]$.
Substituting $Z_{\mathrm c}=P_0+AR_{\mathrm c}$ in the last
equation of \eqref{eq:jointone} gives
$GH+(CA)R_{\mathrm c}=[\,-C\ S\,]$.

Partition the rows of $Z_{\mathrm c}$ and the output columns
into groups of size at most $d$. For each row group $I$ and
column group $J'$ solve
\begin{align*}
 \Tc R'&=(F_{\mathrm c})_{:,J'},\\
 Z'-A_{I,:}R'&=(P_0)_{I,J'},\\
 GH'+(CA)R'&=[\,-C\ S\,]_{:,J'} .
\end{align*}
The unique solution consists of the columns $J'$ of $R_{\mathrm c}$
and $H$, together with $Z'=(Z_{\mathrm c})_{I,J'}$. The pivot
widths in \eqref{eq:width} now sum to $O(d)$, and all other
indices together contribute $O(d)$. The factor $r\size P$ in
the bound for $CA_i$ fits one digit. Each solve therefore costs
$\cost(d^3\ell)$. Even computing $H'$ again for every row group
costs only $\cost(\lceil n/d\rceil^2 d^3\ell)=\cost(n^2d\ell)$
in total.

\Needspace{6\baselineskip}
\subsection{Recovering the row-pass lift at variable precision}\label{sec:costtwo}
In Algorithm~\ref{alg:split}, the number $s$ of row pivots can
exceed $d$. For example, let $p_1,\ldots,p_r$ be distinct primes,
$M=\prod_jp_j$ and $P=a\tr a$ for
$a=(M,M/p_1,\ldots,M/p_r)$. With the first index as support,
$X=(1/p_1,\ldots,1/p_r)$. By the Chinese remainder theorem
its row generates the full product of the coordinate groups
modulo one. Each pivot removes one factor, so $s=r$ even though
$d=1$.

\paragraph{Choosing the precision.}
Use the number of row pivots to set
\[
 m=d+s,\qquad t=\lceil d\ell/m\rceil,\qquad
 \beta=2^t,\qquad h=\lceil\ell/t\rceil .
\]
We have $m\le n$ and $m=O(d\ell)$ by \eqref{eq:sum}, whence
$mt\le d\ell+m=O(d\ell)$ and $dh\le d+m=O(m)$.
For Lemma~\ref{lem:product} take
$\lambda=2^{c(t+\lceil\log(2n)\rceil)}$ with a sufficiently
large absolute integer $c$. An $O(\ell)$-bit entry now fits
$h$ digits, and an $O(t+\log(2n))$-bit entry fits one.

In \eqref{eq:tri}, give the $d$ indices of $G$ and the $2d$
right-hand sides width $h$. For the $\Trw$ indices use
$w_i=1+\lceil\log_\lambda q_i\rceil$. As before,
\eqref{eq:Drel} gives the required entry bounds. The total width is
$O(dh+s+\log\Delta/t)=O(m)$. Hence the solve costs
$\cost(m^3t)=\cost(m^2d\ell)$, absorbing a factor
$1+\log(2n)/t$ into the soft bound. The expanded inverse has
$O(m(t+\log(2n)))=\cost(d\ell)$ bits per entry by Hadamard's
bound. We center the entries of $R_1$ exactly before any dyadic
conversion. This and the construction of \eqref{eq:short}
cost $\cost(n^2d\ell)$ by Proposition~\ref{lem:recovery}.

\paragraph{The dense block of the final system.}
Write the subscript $\mathrm p$ for restriction to the first $s$
rows. The block $(C_0)_{\mathrm p}$ in \eqref{eq:short} has size
$s\times r$. Assigning width $h$ to each of its rows could
exceed the $O(m)$ total. Instead we use
$(C_0)_{\mathrm p}=D_{\mathrm p}-\Theta_{\mathrm p}C$.
A digit expansion of the product leaves a small integral correction.

Use the sign of each entry for all its digits and truncate toward
zero. Write
\[
 C=\sum_{k=0}^{h-1} C'_k\beta^k,\qquad
 \Theta_{\mathrm p}=\sum_{k=1}^h A'_k\beta^{-k}+T,\qquad
 \size T<\beta^{-h}.
\]
The digits have magnitude below $\beta$ since
$\size C<2^\ell\le\beta^h$ and $\size{\Theta_{\mathrm p}}\le1/2$.
One scaled division per entry gives all the fractional digits.
Set $C^{(k)}=\operatorname{trunc}(C/\beta^k)$ entrywise, so
$C^{(0)}=C$ and $C^{(h)}=0$. Define the integer matrix
\begin{equation}\label{eq:digitcorrection}
 E_0=(C_0)_{\mathrm p}+\sum_{k=1}^h A'_k C^{(k)} .
\end{equation}
Substitution gives
\[
 E_0=D_{\mathrm p}-TC-\sum_{k=1}^h A'_k
       \bigl(C/\beta^k-C^{(k)}\bigr),\qquad
 \size{E_0}\le1+d+dh\beta .
\]
Indeed, $\size{TC}<d$ and each truncation error has magnitude
less than one.

Compute \eqref{eq:digitcorrection} modulo the least power of two
exceeding twice this bound and center the result. The modulus
has $O(t+\log(2n))$ bits because $dh=O(m)$. To obtain each
residue of $C^{(k)}$, read the bits of the absolute entry
starting at position $kt$ up to the precision of the modulus,
then apply the sign. Thus extracting all the residues costs
$\cost(dr h(t+\log(2n)))$ with no repeated long divisions.
The $h$ ordinary matrix products for $s>0$ cost
\[
 \cost\bigl(srdh(t+\log(2n))\bigr)
 \subseteq \cost(n^2d\ell),
\]
since $ht\le\ell+t\le2\ell$. For $s=0$ the correction is empty.

\paragraph{Solving for a group of columns.}
Take a set $J'$ of at most $m$ output columns and write
$(U\tr)_{:,J'}=\binom{u}{y}$ with $u$ of height $d$.
The last $r-s$ rows of $y$ are the corresponding rows of
$[\,I_r\ 0\,]_{:,J'}$ because the last rows of $\Theta,W$
vanish and those of $D$ are unit rows. Keep these rows fixed.
Introduce $d$-row variables $x_0,\ldots,x_{h-1}$ and set $x_h=0$.
Solve
\begin{equation}\label{eq:digitpanel}
 \begin{aligned}
 Gu+x_0&=[\,0\ S\,]_{:,J'},\\
 -(\lift)_{\mathrm p}u+E_0y-\sum_{k=1}^h A'_k x_k
    &=[\,I_r\ S_0\,]_{1:s,J'},\\
 x_k-\beta x_{k+1}&=C'_k y \qquad (0\le k<h).
 \end{aligned}
\end{equation}
The recurrence forces $x_k=C^{(k)}y$. By
\eqref{eq:digitcorrection}, substituting these expressions
recovers exactly the selected columns of \eqref{eq:short}.
Thus the square system \eqref{eq:digitpanel} is nonsingular.
Moving the known rows of $y$ to the right merely selects
columns of $E_0$ and $C'_k$, or zero. In particular this
substitution introduces no long columns of $(C_0)_{\mathrm p}$.

Assign width $h$ to the $d$ indices of $u$ and to the at most
$d$ right-hand sides containing columns of $S$ and $S_0$.
All other indices have width one because the entries of
$E_0,C'_k,A'_k$ and $\beta$ fit a single digit at radix $\lambda$.
The total width, including the $dh$ auxiliary indices, is
$O(m+dh)=O(m)$. Using \eqref{eq:block-inverse} and
Lemma~\ref{lem:product} for $\lceil n/m\rceil$ groups costs
\[
   \cost(nm^2t)=\cost(nmd\ell)\subseteq\cost(n^2d\ell).
\]

\Needspace{6\baselineskip}
\subsection{Total cost and output length}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Scanning $P$ handles the zero input. For $P\ne0$,
Proposition~\ref{prop:support} finds the rank and support,
settling the full-rank case. In the remaining cases,
Proposition~\ref{prop:pass} supplies the basis for
Algorithm~\ref{alg:one}. In Algorithm~\ref{alg:split},
\eqref{eq:residual} and Proposition~\ref{lem:elim} supply it
unless it is prescribed. Propositions~\ref{lem:finite}
and~\ref{lem:small} give integrality, positive definiteness
and \eqref{eq:qbound}, using \eqref{eq:saved} for a prescribed basis.

In the first construction \eqref{eq:KVsingle} gives
\eqref{eq:sufficient}, and \eqref{eq:jointone} recovers the lift.
In the second, \eqref{eq:KW} and the column sum bounds of
Section~\ref{sec:alt} give \eqref{eq:sufficient}, and
Proposition~\ref{prop:res} justifies \eqref{eq:short}.
Lemma~\ref{lem:lift} proves unimodularity, \eqref{eq:split}
and \eqref{eq:ubound} in both cases. Restoring the original order
by \eqref{eq:return} preserves the entry bounds. The primitive
generator argument in Section~\ref{sec:intro} proves optimality
of $\size U$ when $r=1$.

Table~\ref{tab:cost} collects the costs. Each entry of $U$ takes
$O(1+d\log\size P)$ bits and each entry of $Q$ takes $O(\ell)$.
Including the permutation and explicit output gives a total of
$\cost(n^2d\ell)$ bit operations for $d>0$, hence
$\cost(n^3\ell)$ in the worst case. All steps are deterministic.
The profile computation of \cite[Section~6]{LiQR} and the inversion
algorithm of \cite[Sections~3--4]{LiInv} require no integer HNF,
so neither construction computes one.
\end{proof}

\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Bit costs for $0<d<n$ with input $P$ alone.
Here $m=d+s$ counts the rank and the nontrivial row pivots.}\label{tab:cost}
\small\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Stage & Algorithm~\ref{alg:one} & Algorithm~\ref{alg:split}\\
\midrule
Support and initial solve & $\cost((n^2+nd^2)\ell)$ & $\cost((n^2+nd^2)\ell)$\\
Column pass, shifts and $Q,S$ & $\cost(n^2d\ell)$ & $\cost(nd^2\ell)$\\
Row pass & --- & $\cost(n^2d\ell)$\\
Triangular coefficients & $\cost(n^2d\ell)$ & $\cost(n^2d\ell)$\\
Joint solve \eqref{eq:jointone} or \eqref{eq:tri} & $\cost(n^2d\ell)$ & $\cost(m^2d\ell)$\\
Centering and final coefficients & --- & $\cost(n^2d\ell)$\\
Final solve \eqref{eq:digitpanel} & --- & $\cost(nmd\ell)$\\
Writing and permuting the outputs & $\cost(n^2d\ell)$ & $\cost(n^2d\ell)$\\
\midrule
Total & $\cost(n^2d\ell)$ & $\cost(n^2d\ell)$\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

\Needspace{11\baselineskip}
\section{Worst-case optimality of the cubic bound}\label{sec:optimal}

We prove Theorem~\ref{thm:output} by exhibiting two families on
which $\Omega(n^2)$ entries of the transformation each require
$\Omega(n\ell)$ bits. In the first family the large entries occur
in the basis of the radical. In the second they occur in the lifts
of the prescribed quotient vectors, regardless of the algorithm.

Throughout this section $N$ denotes the $d\times d$ matrix with ones
on the first superdiagonal and zeros elsewhere. Take $d\ge3$ and
choose any even integer $a\ge n$. Both families have $P=M\tr M$
and $\size P=\Theta(a^2)$, so $\ell=\Theta(\log a)$.
We use the integral factor $M$ to describe the inputs and prove
the lower bounds. The input consists of $P$ in the first case and
of $P$, a support and a quotient basis in the second.

\subsection{The transformations returned on input \texorpdfstring{$P$}{P} alone}
\begin{proof}[Proof of Theorem~\ref{thm:output}\,\textup{(\ref{item:plain})}]
Set $n=2d$ and
\[
 B=I_d-aN,\qquad M=[\,B\ I_d\,].
\]
The first $d$ columns of $M$ are independent, hence they give the
column rank profile of $P$. We have $G=B\tr B$, $C=B\tr$, and
\[
 X=G^{-1}C=B^{-1}=\sum_{k=0}^{d-1}a^k N^k .
\]
Since $X$ is integral, neither algorithm takes a nontrivial pivot.
Both choose $Y=K=I_d$ and $V=0$. Therefore
\[
 U\tr=\begin{pmatrix}-B^{-1}&I_d\\ I_d&0\end{pmatrix},
 \qquad Q=B\tr B.
\]
For $i\le j$, the entry $(B^{-1})_{ij}$ equals $a^{j-i}$.
There are $\Omega(d^2)$ pairs with $j-i\ge d/2$.
Each such entry requires $\Omega(d\log a)$ bits. Thus the radical
block alone occupies $\Omega(d^3\log a)=\Omega(n^3\ell)$ bits.
\end{proof}

\paragraph{The effect of changing the radical basis.}
This family also shows why the choice of output matters. Keep
the same support, quotient basis and Gram matrix, but take
\[
 \widehat U\tr=\begin{pmatrix}-I_d&I_d\\B&0\end{pmatrix}
       =U\tr\diag(B,I_d).
\]
Since $\det B=1$, this is a unimodular change of the radical basis.
We have $M\widehat U\tr=[\,0\ B\,]$ and $\size{\widehat U}=a$.
It satisfies even the first bound in \eqref{eq:ubound}. Indeed,
replacing the first column of $B$ by $e_d$ gives a minor of $M$
of magnitude $(B^{-1})_{1d}=a^{d-1}$, and $\det Q=1$.
The corresponding principal minor of $P$ is $a^{2d-2}$.
Yet $\widehat U$ occupies only $O(n^2\ell)$ bits.

In fact, the last $d$ columns of $U\tr$ and $\widehat U\tr$ coincide.
The lifts themselves are unchanged. The difference in length comes
entirely from the choice of basis for the radical. To force cubic
output for \emph{every} algorithm given a prescribed quotient basis,
we next construct a family on which the lifts alone require that
many bits.

\Needspace{12\baselineskip}
\subsection{A prescribed basis for which every lift is large}
\begin{proof}[Proof of Theorem~\ref{thm:output}\,\textup{(\ref{item:fixed})}]
Take $n=d+1$ and
\[
 B=\diag(1,\ldots,1,2)-aN,\qquad M=[\,B\ e_d\,].
\]
Use the first $d$ indices as support. Then $G=B\tr B$,
$\size P=a^2+4$ and
\[
 X=B^{-1}e_d=\frac12(a^{d-1},a^{d-2},\ldots,a,1)\tr .
\]
Since $a$ is even, $\Gamma=\ZZ^{d-1}\times\frac12\ZZ$.
Prescribe the basis $Y$ whose columns are
\[
 y_j=e_j+\tfrac12e_d\quad (j<d),\qquad y_d=\tfrac12e_d .
\]
Subtracting the last column from each earlier one gives the
standard basis of $\ZZ^{d-1}$ in the first $d-1$ coordinates.
Thus $Y$ is a basis of $\Gamma$. Its entries belong to
$\{0,\tfrac12,1\}$. Each column has absolute sum at most $3/2$, so
\[
 \size{Y\tr GY}\le(3/2)^2\size G\le d\size P.
\]
In particular $Y$ satisfies both conditions in \eqref{eq:saved}.

For each $j$, let $\binom{u_j}{v_j}\in\ZZ^d\times\ZZ$ be \emph{any}
lift of $y_j$. It must satisfy $u_j+Xv_j=y_j$. The last coordinate
gives $2(u_j)_d+v_j=1$, forcing $v_j$ to be odd. Hence
\[
 |(u_j)_i|\ \ge\ \tfrac12 a^{d-i}-1
 \qquad (1\le i\le\lfloor d/2\rfloor,\ 1\le j\le d).
\]
There are $d\lfloor d/2\rfloor$ such entries, each requiring
$\Omega(d\log a)$ bits. The lifts alone therefore require
$\Omega(n^3\ell)$ bits, although the prescribed basis occupies only
$O(d^2)$ bits.
\end{proof}

\paragraph{Scope of the lower bounds.}
Both families have $d=\Theta(n)$. They establish worst-case
optimality up to polylogarithmic factors for the cubic bound.
They leave open the optimal dependence on $d$ at lower ranks,
the complexity of computing $Q$ alone, and the minimum cost
when the algorithm may choose all bases and lifts.

\Needspace{11\baselineskip}
\section{Worked examples and computational checks}\label{sec:examples}
We return to the example in the introduction to show how
different transformations can encode the same representations.
We then examine the sharpness of the coefficient bound and the
need to center before rounding.
\Needspace{5\baselineskip}
\subsection{Two lifts of the same quotient basis}\label{sec:same}
Return to the opening example, with $a=(15,3,5)$ and $P=a\tr a$.
Taking the first index as support gives $G=[225]$ and
$X=(1/5,1/3)$. Both algorithms yield $\Gamma=(1/15)\ZZ$,
$Y=[1/15]$, $S=[15]$ and $Q=[1]$.

\paragraph{The column pass.}
The pivot row in Algorithm~\ref{alg:one} is $(3,5)/15$.
Neither entry has order $15$. Here $u=1$, $p=5$ and $g=3$.
Lemma~\ref{lem:aux} gives $b=e_2$, so $t=(2,-1)\tr$,
$K=R=\diag(5,3)$ and $V=t$.

\paragraph{The row pass.}
Algorithm~\ref{alg:split} starts with pivot $(1/5,1/3)$ and residual
$(0,-1/3)$. Centering twice the residual gives the next pivot.
The row basis and its defining equations yield
\[
 D=\begin{pmatrix}1/5&1/3\\0&1/3\end{pmatrix},\quad
 \Trw=\begin{pmatrix}1&0\\-10&1\end{pmatrix},\quad \Er=\binom10,\quad
 R_1=\frac1{225}\begin{pmatrix}1&15\\10&150\end{pmatrix}.
\]
Centering $150/225$ gives $-1/3$, so $W=(1/15,-1/3)\tr$ and
$\lift=(1,10)\tr$.

\paragraph{The two transformations.}
In the notation of \eqref{eq:split}, the algorithms return
\[
 U^{(1)}=\begin{pmatrix}-1&5&0\\-1&0&3\\0&2&-1\end{pmatrix},
 \qquad
 U^{(2)}=\begin{pmatrix}-1&5&0\\0&-5&3\\0&2&-1\end{pmatrix}.
\]
Both have determinant one and satisfy $aU\tr=(0,0,1)$.
Subtracting the first row of $U^{(1)}$ from its second row gives
$U^{(2)}$. Thus the two algorithms choose the same lift and
different bases of the radical.

We can now recover all solutions in the opening example. Using $U^{(1)}$ in
\eqref{eq:fiber}, we obtain every representation of $49$ exactly
once as
\[
 x=z_1\begin{pmatrix}-1\\5\\0\end{pmatrix}
  +z_2\begin{pmatrix}-1\\0\\3\end{pmatrix}
  +y\begin{pmatrix}0\\2\\-1\end{pmatrix},
 \qquad z_1,z_2\in\ZZ,\quad y\in\{-7,7\}.
\]
For instance, imposing $x_1=0$ amounts to setting $z_2=-z_1$.

\Needspace{17\baselineskip}
\subsection{Avoidable and unavoidable coefficient growth}\label{sec:large}
Return to the family $a=(4m,2m-2,2m-1)$ of
Section~\ref{sec:prior}, with $m\ge4$ even, and take the first index
as support. Since $2m-1$ is its own inverse modulo $4m$, the case
$g=1$ of Lemma~\ref{lem:pivot} gives
\[
 U^{(1)}=\begin{pmatrix}
 1-m & 1 & 2m-2\\
 1-2m & 0 & 4m\\
 1-m & 0 & 2m-1
 \end{pmatrix}.
\]
Direct multiplication gives $a(U^{(1)})\tr=(0,0,1)$ and
$\det U^{(1)}=1$. Thus $\size{U^{(1)}}=4m$ throughout this family.

At $m=6$ the fixed-order update of Section~\ref{sec:prior} can
produce the relation $(22,-55,2)$, while Algorithm~\ref{alg:one}
gives $\size{U^{(1)}}=24$. A still smaller matrix exists. Taking
$(1,2,-4)$, $(0,11,-10)$ and $(0,-1,1)$ as the successive rows
of $U$ gives a unimodular transformation with $\size U=11$.
This illustrates why Theorem~\ref{thm:main} restricts the
claim about minimizing $\size U$ to nullity one.

In nullity one, large coefficients can be forced by the input.
For an integer $a\ge2$, let $B$ be the $d\times(d+1)$ matrix with
diagonal entries $1$, superdiagonal entries $-a$ and all other
entries zero. The equations $Bx=0$ read $x_i=ax_{i+1}$, so
the radical of $P=B\tr B$ has primitive generator
$(a^d,a^{d-1},\ldots,a,1)\tr$. The first row of every admissible
$U$ is the transpose of this vector up to sign. Since
$a^2\le\size P\le1+a^2$, a single entry may require
$\Theta(d\log\size P)$ bits.

\Needspace{5\baselineskip}
\subsection{Why centering precedes approximation}\label{sec:half}
A short dyadic approximation to $Y$ suffices to recover $Q$ and
$S$. The exact solve in \eqref{eq:tri} uses $S$ to recover $Y$
before computing the fractional parts. What would happen if we
substituted $\wh Y$ for $Y$ in the product $LY$?

Take $d=11$. Let $B$ be upper bidiagonal with diagonal $3$ and
superdiagonal $1$, and put $M=[\,B\mid 2e_d\,]$ and $P=M\tr M$.
Choosing the first $d$ indices gives $\size P=10$ and
$X_i=2(-1)^{d-i}/3^{d-i+1}$. The first pivot has order
$q=3^{11}=177147$, so $Y_{11}=1/q$. In the row pass we can use
the first row of $X$ alone, with multiplier
$2^{-1}\bmod q=88574$. The corresponding centered residue is
\[
 W_{11}=\ctr(88574/177147)=-88573/177147 .
\]
The precision in \eqref{eq:precision} is $p_0=16$. Since
$1/q<2^{-16}$, truncation gives $\wh Y_{11}=0$. Substituting this
value into the residue calculation would give zero in place of a
number close to $-1/2$. Algorithm~\ref{alg:split} computes the exact
residue first. Only after centering does it use dyadic arithmetic
to recover the integral matrices in Proposition~\ref{lem:recovery}.

\Needspace{13\baselineskip}
\subsection{Exact arithmetic checks}
The supplementary programs use Python's standard library and exact
rational arithmetic. Run \texttt{cubic\_checks.py} and
\texttt{output\_checks.py} with Python 3.10 or later and assertions
enabled. The first program compares the two-sided expansion with
direct inversion, tests the column equations on synthetic factors,
and compares the row equations and their digit expansion with direct
solutions. The row tests include $s>d$, unused coordinates and
half-integer ties.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\captionof{table}{Exact checks of the recovery steps and output families.}\label{tab:tests}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
Test family & Instances\\
\midrule
Inverse extraction in Lemma~\ref{lem:product} & 100\\
Column recurrence and grouped solves in Section~\ref{sec:costone} & 80\\
Row records and digit expansion in Section~\ref{sec:costtwo} & 92\\
Both transformations on the first family in Theorem~\ref{thm:output} & 30\\
Prescribed quotient bases in Theorem~\ref{thm:output} & 30\\
\bottomrule
\end{tabular*}
\end{minipage}
\end{center}

The second program checks the two output families for $3\le d\le12$
and three choices of $a$ per rank. It also verifies the examples of
interacting pivots, changes of coordinates, common bases, coefficient
growth and centering. All checks passed. The programs test the
algebraic identities on finite inputs using ordinary rational elimination.
The bit bounds in Section~\ref{sec:cost} rely on the fast algorithms
cited there.

\paragraph{Earlier elimination tests.}
The elimination and shift rules are unchanged by the new recovery
systems. In an earlier comparison of $490$ inputs, including all $241$
positive semidefinite integral matrices of order three with diagonal in
$\{0,1,2\}$, Algorithm~\ref{alg:one} returned the same $Q$ whether or
not the transformation was requested. The two methods chose different
Gram matrices on one input. Given the support and quotient basis of
Algorithm~\ref{alg:one}, Algorithm~\ref{alg:split} preserved $Q$ in all
$490$ cases and returned a different valid transformation in $88$.
These historical counts concern the elimination choices and are separate
from the checks in Table~\ref{tab:tests}.

\Needspace{12\baselineskip}
\section{Conclusion}
Two deterministic algorithms split an integral positive semidefinite form
of rank $d>0$ in $\cost(n^2d\ell)$ bit operations. The column pass fixes
the quotient basis and its lifts together. The row pass allows the user
to preserve a basis chosen earlier. In both cases, the sum of the pivot
lengths controls the size of an exact linear system that recovers the
transformation.

\emph{The improved cubic bound is worst-case optimal up to polylogarithmic
factors for the explicit outputs of both algorithms.} For a prescribed basis,
the lower bound applies to every algorithm that writes down its lifts.
When both the quotient basis and the lift are free, the same input can
admit transformations of very different lengths. Can one exploit this
freedom to compute a valid pair in $\cost(n^{3-\delta}\ell)$ bit
operations for some constant $\delta>0$?

A second question concerns the largest coefficient. In nullity one,
the primitive radical generator forces the optimum, and both algorithms
attain it. For higher nullity, how closely can one approximate the
minimum of $\size U$ within the same bit bound?

\Needspace{14\baselineskip}
\section*{Disclosure of AI assistance}
\phantomsection\addcontentsline{toc}{section}{Disclosure of AI assistance}
This work grew out of the author's joint research with Phong
Q.~Nguyen, described in an unpublished manuscript~\cite{LN16}
and a subsequent paper~\cite{LN}. A further source of ideas was
the author's study of Klein and Reuter's elimination method~\cite{KR}.

The author used OpenAI's ChatGPT to assist with algorithm design,
the derivation and checking of proofs and bit-complexity bounds,
and the preparation and execution of the reference programs.
ChatGPT also assisted with the literature search, drafting and
typesetting.

The proofs and the complexity analysis have not undergone independent
peer review or formal verification.

\Needspace{30\baselineskip}
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\small
\bibliographystyle{alpha}
\bibliography{\jobname-generated}

@misc{LiInv,
  author = {Jianwei Li},
  title = {Faster inversion of integer and polynomial matrices},
  year = {2026},
  howpublished = {\href{https://hexagonmath.org/pdf/2612.07964v1}{Hexagon:2612.07964v1}}
}

@misc{LiQR,
  author = {Jianwei Li},
  title = {Faster exact {QR} decomposition and {Gram}--{Schmidt} orthogonalization over the integers: Applications to size reduction and loose reduction},
  year = {2026},
  howpublished = {\href{https://hexagonmath.org/pdf/2612.08061v2}{Hexagon:2612.08061v2}}
}

@misc{ZW,
  author = {Yang Zhou and Mingsheng Wang},
  title = {Deterministic {Smith} and {Hermite} forms via {Schur} complements},
  year = {2026},
  howpublished = {\href{https://hexagonmath.org/pdf/2612.09082v1}{Hexagon:2612.09082v1}}
}

@book{BZ,
  author       = {Richard P. Brent and Paul Zimmermann},
  title        = {Modern Computer Arithmetic},
  publisher    = {Cambridge University Press},
  year         = {2010},
  note         = {\href{https://arxiv.org/abs/1004.4710}{arXiv:1004.4710}}
}

@inproceedings{KR,
  author       = {Kim-Manuel Klein and Janina Reuter},
  title        = {Faster lattice basis computation via a natural generalization of the {Euclidean} algorithm},
  booktitle    = {Proceedings of the 57th Annual ACM Symposium on Theory of Computing (STOC)},
  pages        = {2179--2190},
  publisher    = {ACM},
  year         = {2025},
  note         = {\href{https://doi.org/10.1145/3717823.3718138}{doi:10.1145/3717823.3718138}. Numbering follows \href{https://arxiv.org/abs/2408.06685v2}{arXiv:2408.06685v2}}
}

@unpublished{LN16,
  author       = {Jianwei Li and Phong Q. Nguyen},
  title        = {Computing a lattice basis revisited},
  year         = {2016},
  note         = {Unpublished manuscript dated 14 July, Sections~4.2--4.3}
}

@inproceedings{LN,
  author       = {Jianwei Li and Phong Q. Nguyen},
  title        = {Computing a lattice basis revisited},
  booktitle    = {Proceedings of the 2019 International Symposium on Symbolic and Algebraic Computation (ISSAC)},
  pages        = {275--282},
  publisher    = {ACM},
  year         = {2019},
  note         = {\href{https://doi.org/10.1145/3326229.3326265}{doi:10.1145/3326229.3326265}. Numbering follows the \href{https://inria.hal.science/hal-03067825v1}{extended version, HAL-03067825v1}}
}

@article{Kanold,
 author={Hans-Joachim Kanold}, title={{\"U}ber eine zahlentheoretische {Funktion} von {Jacobsthal}},
 journal={Mathematische Annalen}, volume={170}, pages={314--326}, year={1967}, note={\href{https://eudml.org/doc/161543}{EuDML 161543}}
}

@article{Iwaniec,
 author={Henryk Iwaniec}, title={On the problem of {Jacobsthal}},
 journal={Demonstratio Mathematica}, volume={11}, pages={225--232}, year={1978},
 note={\href{https://doi.org/10.1515/dema-1978-0121}{doi:10.1515/dema-1978-0121}}
}
\endgroup
\end{document}